\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Joint avoidance of rational targets and height bounds for residue arrays},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Simultaneous exceptions, rational reconstruction, height, Bernoulli residues, Fermat quotients}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}

\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Joint avoidance and height bounds]{Joint avoidance of rational targets\\ and height bounds for residue arrays}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
We study simultaneous disagreement with rational targets for
$B_{p-3}$ and $q_p(2)$. For any two distinct pairs of logarithmic
height $o(X)$, the lower proportion of primes at which at least
one pair has two defined disagreements is at least $1086/14311$.
A joint determinant and a bound on the masses of individual
cells limit the number of exceptional fixed pairs. An auxiliary
polynomial criterion separates fixed targets from uniform
avoidance on moving height balls. For arbitrary residue arrays
we determine two sharp minimax laws, according to whether
undefined comparisons count. The four questions about the
actual sequences remain open.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:intro12}
The separate abundance of two sets of primes need not force a
positive intersection. For Bernoulli residues and Fermat
quotients a joint determinant supplies additional information
about simultaneous matches. We use this to control how many
rational pairs can have small sets of simultaneous disagreements.
The distinction between varying the target once per cutoff and
varying it once per prime is essential.

For $p>5$ let
\[
 b_p=B_{p-3}\bmod p,\qquad f_p=(2^{p-1}-1)/p\bmod p,
 \qquad \frac{z}{e^z-1}=\sum_{j\ge0} B_j\frac{z^j}{j!}.
\]
For $c=h/k$ in lowest terms with $k>0$ put
$H(c)=\log(2+|h|+k)$. Write $E(X,c)$ for the number of primes
$5<p\le X$ for which $p\nmid k$ and $k\xi_p\ne h$ in
$\mathbb F_p$, with $\xi_p$ the specified coordinate.
For a pair $(a,b)$ write $J(a,b)$ for the primes where both
comparisons are defined and both disagree. Write $\pi(X)$ for
the number of primes up to $X$. All ordinary proportions below
use this denominator unless indicated otherwise.

\subsection{Main results}
\begin{introtheorem}[Two targets]\label{th:two19}
For each $X$ let $(a,b)$ and $(a',b')$ be distinct rational
pairs whose four logarithmic heights are $o(X)$. Then
\[
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\in J(a,b)\cup J(a',b')\}}{\pi(X)}
 \ge\frac{1086}{14311}.
\]
For two distinct fixed pairs the lower relative density of
this union with weight $1/p$ is at least $181/1331$.
\end{introtheorem}
See Corollary~\ref{cor:r14points}. The pair that contributes
the disagreement may vary with the prime.

\begin{introtheorem}[Exceptional fixed pairs]\label{th:cap19}
For fixed rational pairs define
\[
 d^+(a,b)=\limsup_{X\to\infty}
 \frac{\sum_{p\le X,\ p\in J(a,b)}1/p}{\sum_{5<p\le X}1/p}.
\]
For $(\lambda,N)=(0.0679,1),(0.1893,2),(0.30,7)$ one has
\[
 \#\{(a,b)\in\mathbb Q^2:d^+(a,b)<\lambda\}\le N .
\]
\end{introtheorem}
Theorem~\ref{th:r14pack} proves the full threshold function.
The identities of the exceptional pairs are unknown. In
particular the two theorems leave open the question at $(0,0)$.

\subsection{Proof strategy and dependencies}
Our inputs include the single-coordinate determinant estimates in
\cite{P07}, developed from the methods of Matsusaka and
Bachmann~\cite{Matsdet,Bachdet}, and the scalar profiles of
Ogarko~\cite{OgarkoW,OgW}. The joint matrix uses two orders at
each shift. Its cells are subsequently subject to row and column
constraints. For height bounds we also use the geometry of the
congruence lattice, independently of the analytic estimate
for a particular cell.

\begin{center}
\begin{tikzpicture}[n/.style={draw,align=center,text width=3.9cm,minimum height=1.08cm,font=\small},e/.style={n,dashed,draw=citeblue},m/.style={n,thick,fill=black!6},a/.style={-{Stealth}}]
\node[e] (i) at (0,0) {Scalar estimates\\ \cite{P07}};
\node[n] (j) at (5,0) {Joint matrix\\ Thm.~\ref{th:r13match}};
\node[m] (k) at (10,0) {Two pairs\\ Thm.~\ref{th:two19}};
\node[n] (l) at (0,-1.7) {Marginal bounds\\ Thm.~\ref{th:pack10}};
\node[n] (z) at (5,-1.7) {Mixed estimate\\ Thm.~\ref{th:r14mixed}};
\node[m] (w) at (10,-1.7) {Fixed pairs\\ Thm.~\ref{th:cap19}};
\draw[a] (i)--(j);\draw[a] (i)--(l);\draw[a] (j)--(z);
\draw[a] (z)--(k);\draw[a] (z)--(w);
\draw[a] (l.south)--++(0,-.4)-|(w.south);
\end{tikzpicture}
\end{center}
The dashed node gives the external input. White nodes indicate
intermediate estimates and shaded nodes the conclusions.

\subsection{Notation for the scalar estimates}
For a scale $Z$ the matching mass for a continuous weight $g$ is
\[
 \frac{24}{Z}\sum_{\substack{5<p\le Z\\k\xi_p=h\bmod p}}
                             g(24p/Z)\log p .
\]
The Fermat weight is zero outside $[24/11,24]$ and linear between
the successive vertices $(24/11,0),(4,5/3),(24,0)$. The two
budgets are $C_*=7+8\log 2$ and $C_+=11711/1000$.
The Bernoulli weight is $W$ from Proposition~8.2\,\cite{P07}
with budget $13-5/6$. These estimates hold for a single
comparison of logarithmic height $o(Z)$ at every scale by
Theorems~11.3\,\cite{P07}, 12.2\,\cite{P07} and
Corollary~12.4\,\cite{P07}. For the two-order matrix we use
Bachmann's even and odd functions
\[
 E_{a,j}(t)=(t+a)^{-j}+(-1)^j(t-a)^{-j},\quad
 O_{a,j}(t)=(t+a)^{-j}-(-1)^j(t-a)^{-j}.
\]
Write $E_{a,j}O_{b,l}=\sum_{u,k}\gamma_{u,k}O_{u,k}$ by
partial fractions with $u\in\{a,b\}$. Put
\[
 F_{u,k}(x)=\sum_{\substack{i\in\mathbb Z,\ i\equiv u\bmod 2\\|i-x|<u}}
                 |i-x|^{-k}.
\]
This fixes the normalizations of the scalar results used below.

\section{Simultaneous exceptions and the order of the quantifiers}
\label{sec:jointF}

We first retain the balanced budget $C_*$ to identify what can
be concluded at that cost. Section~\ref{sec:packing10} then uses
the stronger $C_+$ and replaces the bound of $32$ by $9$.

For $a,b\in\mathbb Q$ let $J(a,b)$ consist of primes $p>5$ at
which both comparisons are defined and
\[
             b_p\ne a\bmod p,\qquad f_p\ne b\bmod p .
\]
Write $J_X(a,b)$ for the number of such primes up to $X$.
For a set of primes $D$ put
\[
     \ell_X(D)=\frac{\sum_{5<p\le X,\ p\in D}1/p}
                       {\sum_{5<p\le X}1/p},\qquad
     \delta_B=\frac{1156}{2835},\quad
     \delta_F=1-\frac{11C_*}{200},\quad
     \delta=\min(\delta_B,\delta_F)=\delta_F .
\]
An upper density conclusion for all but finitely many fixed
pairs can be extracted without an independence hypothesis.

\begin{theorem}\label{th:jointupper}
Outside a set of at most two ordered pairs $(a,b)\in\mathbb Q^2$,
\[
    \limsup_{X\to\infty}\frac{J_X(a,b)}{\pi(X)}
       \ \ge\ \limsup_{X\to\infty}\ell_X(J(a,b))
       \ \ge\ \frac{\delta}{2}>\frac{155}{1000}.
\]
If there are two exceptional pairs for the logarithmic inequality,
their first coordinates differ and their second coordinates differ.
More generally, for every $0<\lambda<\delta$ there are at most
\[
                   2\left\lfloor\frac{\delta}{\delta-\lambda}
                       \right\rfloor
\]
pairs with $\limsup_X\ell_X(J(a,b))<\lambda$. In particular at
most $60$ pairs can have this upper density below $30\%$. Proposition~\ref{prop:sharp32} sharpens this last figure to $32$.
The theorem does not identify the exceptional pairs.
\end{theorem}

\begin{proof}
We first work with a finite collection of distinct pairs.
Delete the finitely many primes at which a denominator vanishes
or two distinct rational numbers in the same coordinate become
equal. These primes have total normalized mass $o(1)$.
View the pairs as edges of a bipartite graph on two copies of
$\mathbb Q$.

\emph{Step 1. Edges with a common endpoint.}
If $k$ pairs have the same first coordinate $a$, then at a prime
where $b_p\ne a$ at most one of their second coordinates can
equal $f_p$. Consequently
\[
 \sum_{j=1}^k{\bf1}_{J(a,b_j)}(p)
           \ge (k-1){\bf1}_{b_p\ne a}.
\]
For $k$ pairs with the same second coordinate the corresponding
bound has $\mathbf1_{f_p\ne b}$ on the right. Apply the weights
in $\ell_X$, then Theorems~11.4\,\cite{P07} and~12.2\,\cite{P07}.
For either type of common endpoint the lower limit of the sum
is at least $(k-1)\delta$. If every individual upper limit is
strictly below $\lambda$, this implies
\[
                   (k-1)\delta<k\lambda,\qquad
                   k<\frac{\delta}{\delta-\lambda}.
\]
In particular for $\lambda=\delta/2$ no two edges share an
endpoint.

\emph{Step 2. Disjoint edges.}
If three edges have distinct first coordinates and distinct
second coordinates, at any retained prime there can be a
match in the first coordinate of at most one edge, and in the
second coordinate of at most one edge. At least one
edge therefore contributes a simultaneous exception.
The lower limit of the sum of the three masses is at least one.
Thus these three upper limits cannot all be below
$\lambda<\delta<1/3$. Together with Step 1 this proves the
assertion for $\lambda=\delta/2$.

\emph{Step 3. Counting more generally.}
Retain only the edges with upper limit below $\lambda$ and
put $D=\lfloor\delta/(\delta-\lambda)\rfloor$. The maximum
degree is at most $D$ and there are no three disjoint edges.
If a vertex has degree at least three, delete it temporarily.
Two disjoint remaining edges would leave an unused neighbor
of that vertex, producing three disjoint edges. Hence the
remaining edges are pairwise incident. In a bipartite graph
such a family is a star, since an edge meeting both $(a,b)$
and $(a,b')$ with $b\ne b'$ has to use $a$. At most $D+D$
edges were present. If the maximum degree is at most two,
each component with edges is a path or an even cycle. Selecting
alternate edges gives a disjoint family with at least half of
all edges. There are thus at most four edges, enough when
$D\ge2$. If $D=1$ all edges are disjoint and at most two occur.
This proves the finite bound. It holds for the full set of
rational pairs, since any violation would have a finite witness.
For $\lambda=3/10$ the inequality $\delta>31001/100000$
gives $\delta/(\delta-3/10)<31$.

\emph{Step 4. Ordinary upper density.}
For a set $D'$ of primes with counting function $A(x)$,
partial summation gives
\[
       \sum_{\substack{p\le X\\p\in D'}}\frac1p
          =\frac{A(X)}X+\int_2^X\frac{A(t)}{t^2}\,dt .
\]
If $A(t)\le u\pi(t)$ for all large $t$, this sum is bounded
by $u\sum_{p\le X}1/p+O(1)$. The sum of prime reciprocals
diverges. Letting $u$ decrease to the ordinary upper density
proves the first inequality.
\end{proof}

The qualifier on the two pairs matters, particularly for $(0,0)$.
Even the order of the limits is essential. In the next proposition
the two sequences are artificial and need only satisfy
(11.2)\,\cite{P07} for the Bernoulli pair $(g,C)$ and the
Fermat pair $(g,C_*)$, respectively, for every moving rational
target of height $o(Z)$. Write $J$ for the corresponding
simultaneous exceptions.

\begin{proposition}\label{prop:jointmodels}
Within this comparison class the bound $\delta/2$ in
Theorem~\ref{th:jointupper} cannot be increased if at most
two pairs may be excluded. Nor can the number two be reduced
at the stated threshold. There is also a single example for
which, for \emph{every} fixed $(a,b)\in\mathbb Q^2$, both the
ordinary and the logarithmic lower densities of $J(a,b)$ are
zero and both upper densities are one.
\end{proposition}

\begin{proof}
\emph{Step 1. Constant proportions.}
A finite distribution of rational labels in each coordinate
obeys the corresponding scale bound if its largest atom has
mass at most $1-\delta_B$ or $1-\delta_F$, respectively,
and the actual counts in prime order are the prescribed
fractions up to $O(1)$. This follows by partial summation as
in Theorem~11.10\,\cite{P07}. A moving target $h/k$ distinct
from a fixed label $u/v$ can match that label only at primes
dividing $hv-ku$, whose logarithmic mass is at most
$H(h/k)+H(u/v)+O(1)$. The finitely many undefined comparisons
for the fixed labels have negligible mass. Counts within $O(1)$
for any finite list of joint masses can be realized by assigning
the first atom of weight $\theta$ at the increments of
$\lfloor i\theta\rfloor$, and then assigning the next atom
on the unused indices in its conditional proportion. Induction
gives the required counts.

Take equal masses on $(0,1)$ and $(1,0)$. Both $(0,0)$ and
$(1,1)$ have no simultaneous exceptions. To see sharpness of
the threshold use instead
\[
 \begin{array}{c|cccc}
    \text{joint label}&(0,1)&(1,1)&(2,0)&(3,0)\\ \hline
    \text{mass}&\delta/2&\delta/2&4/7&3/7-\delta .
 \end{array}
\]
The largest first-coordinate mass is $4/7<1-\delta_B$,
and the largest second-coordinate mass is $1-\delta$.
The simultaneous exception densities at $(0,0),(1,0),(2,1)$
are respectively $\delta/2,\delta/2,3/7-\delta$.
The last is smaller than $\delta/2$ since $\delta>2/7$.

\emph{Step 2. A construction for all fixed targets at once.}
List rational pairs $(a_j,b_j)$, $j\ge1$, so each occurs
infinitely often. On successive blocks $X_{j-1}<p\le X_j$,
place the two labels
\[
                 (a_j,b_j+1),\qquad(a_j+1,b_j)
\]
alternately in prime order. Choose $X_0>5$ and the cutoffs
recursively so that all four coordinate heights in block $j$
are below $\tfrac12\log X_{j-1}$ and
\[
              \log\log X_j\ge j\log\log X_{j-1}+j.
\]
The list is chosen in advance, so at each cutoff the heights
for the next block are known. Increasing $X_0$ if needed,
all denominators in each block are smaller than its first prime.

For either weight $G(t)$ let $a_0>0$ be its left support endpoint.
The interval $[a_0 Z,Z]$ meets at most two blocks for large $Z$,
since the ratios of consecutive cutoffs tend to infinity.
All labels there have height at most $\tfrac12\log Z$. For a moving
target of height $o(Z)$, accidental congruences with a different
rational label have logarithmic mass $o(Z)$ by the integer
divisibility argument in Step 1, applied to at most four labels.
In each block, primes assigned a label equal to the target form
at most one alternating class. On any subinterval the two
alternating counts differ by at most one. Partial summation
against $G(p/Z)\log p$, whose total variation on $[a_0Z,Z]$
is $O(\log Z)$, bounds the selected weighted sum by half the
full sum plus $O(\log Z)$ per block. Thus the left side of
(11.2)\,\cite{P07} is at most $A_0'/2+o(1)$ for the appropriate
area $A_0'$. This is below the corresponding constant.

For a fixed pair $(a,b)$, every block indexed by $(a,b)$
contains no simultaneous exceptions. Every block indexed by
$(a+2,b+2)$ consists entirely of simultaneous exceptions,
since the respective differences are two or three. At $X_j$
the preceding blocks contribute a vanishing proportion for
both counts. This follows from the prime number theorem and
$\sum_{p\le x}1/p\sim\log\log x$, the latter also following
by partial summation. Taking the two subsequences proves the
asserted limits.
\end{proof}

\subsection{The exact comparison bound at thirty percent and rigidity}
\label{sec:sharp32}

\begin{proposition}\label{prop:sharp32}
At most $32$ fixed rational pairs have upper relative logarithmic
density of simultaneous exceptions strictly below $3/10$. This
number is attained in the comparison class of
Proposition~\ref{prop:jointmodels}. The same conclusions hold
for upper relative ordinary density.
\end{proposition}
\begin{proof}
Start with any finite set of such pairs. By the graph argument
in Theorem~\ref{th:jointupper} all edges can be covered by two
vertices. Indeed, if the maximum degree is at most two,
decompose into paths and even cycles. In a path with $k$
edges the even-numbered vertices starting with vertex two give
a cover of size $\lceil k/2\rceil$ equal to the maximum matching
size. Alternating vertices give the same equality on an even cycle.
Summing gives at most two. In higher degree use the vertex and
the center of the remaining star in Step~3 of that proof.

Take a subsequence along which the normalized logarithmic masses
of all the cells of this finite graph converge, including a
residual label on each side. Write $\mu$ for the limiting
probability measure. In Step~1 of the proof above retain the
two different constants. A first-coordinate vertex has degree
at most three, since $\delta_B/(\delta_B-0.3)<4$. A
second-coordinate vertex has degree at most thirty. Two
second-coordinate vertices of degrees at least three cannot
coexist. Indeed at a vertex of degree $k\ge3$ the mass of a
mismatch in that coordinate is less than $0.3k/(k-1)\le0.45$.
The two match sets would be disjoint with masses greater than
$0.55$ each.

Thus a set of more than $32$ edges would have exactly $33$,
covered by vertices $a,b$ of respective degrees three and thirty
with no edge between them. Write $L=\{b_p\ne a\}$ and
$R=\{f_p\ne b\}$ in the limiting table. For each of the three
distinct neighbors $b_i$ of $a$,
\[
 \mu(L\cap\{f_p=b_i\})>\mu(L)-0.3\ge\delta_B-0.3 .
\]
They are disjoint subsets of $R$. Hence
$\mu(R)>3(\delta_B-0.3)>9/29$. The vertex of degree thirty
gives $\mu(R)<30(0.3)/29$, a contradiction.

To attain the bound, use a distinguished label zero in both
coordinates, $29$ further first labels and two further second
labels. Prescribe
\[
 \mu(L)=0.408,\qquad \mu(R)=0.3101,\qquad
 \mu(L\cap R)=0.295
\]
where now $a=b=0$. Thus the other three masses are $0.113$,
$0.0151$, $0.5769$. Within each cell use independent uniform
choices among the indicated nonzero labels. The largest atoms
are $0.592$ and $0.6899$, within the two allowed caps.
The joint exception mass at $(0,0)$ is $0.295$. At the other
$29$ pairs with second label zero it is
$0.3101-0.295/29<0.3$. At the two other pairs with first
label zero it is $0.408-0.295/2<0.3$. All masses are rational,
so repeat a finite period in prime order as in
Proposition~\ref{prop:jointmodels}. The ordinary conclusion
follows by partial summation for the upper bound, and by the
same periodic construction for equality.
\end{proof}

\begin{corollary}\label{cor:jointstability}
Suppose two distinct pairs $(a_i,b_i)$, $i=1,2$, have upper
relative logarithmic joint densities $u_i<\delta/2$. Outside
a set of upper relative logarithmic density at most $u_1+u_2$,
the two arithmetic residues take just the two possible pairs
\[
                      (a_1,b_2),\qquad (a_2,b_1).
\]
Each of these two cells has lower relative logarithmic density
at least $\delta_B-u_1-u_2$. In particular, if $u_1=u_2=0$,
every other fixed pair has lower relative logarithmic joint
density at least $\delta_B$.
\end{corollary}
\begin{proof}
The first labels are distinct, as are the second labels.
Discard the finitely many collisions and bad denominators.
Outside the union of the two exceptional sets there must be
one match for each pair. These matches must occur in different
coordinates, giving precisely the two cells displayed. A
mismatch to $a_1$ then forces the second cell and a mismatch
to $a_2$ the first. Subtract the upper mass of the union from
the corresponding lower bounds. Finally a fixed target pair
blocking both cells must be one of the original pairs, since
each coordinate can match at most one cell.
\end{proof}

\subsection{The exact number of exceptional pairs at every threshold}
\label{sec:packing10}

We now use the stronger Fermat bound in Corollary~12.4\,\cite{P07}.
The examples at $15.5\%$ and $30\%$ belong to a single
step function. Its steps depend on both marginal bounds. Even
when the two largest possible degrees are known, attaining
both of them may cost one edge.

\begin{theorem}[Two marginal constraints]\label{th:pack10}
Let $0<\varphi<\beta<1/2$. Assume $\varphi<1/3$ and
$\beta\le3\varphi/2$. Alternatively assume
$1/3\le\varphi\le3/8$, $\beta\le4/9$. In a finite probability table let every
row have mass at most $1-\beta$ and every column mass at most
$1-\varphi$. Write
\[
 x_a=\Pr(U\ne a),\quad y_b=\Pr(V\ne b),\quad
 t_{ab}=\Pr(U\ne a,\ V\ne b)
\]
for its coordinate variables $U,V$. For $0<\lambda<\varphi$ put
\[
 k=\left\lceil\frac{\beta}{\beta-\lambda}\right\rceil-1,
 \qquad m=\left\lceil\frac{\varphi}{\varphi-\lambda}\right\rceil-1.
\]
The maximum possible number of pairs with $t_{ab}<\lambda$,
allowing the table size to vary, is
\[
 M_{\beta,\varphi}(\lambda)=
 \begin{cases}
  m+1,& k=1,\\[2pt]
  k+m-1+\mathbf 1_{\{k(\beta-\lambda)<m\lambda/(m-1)\}},
       &k\ge2 .
 \end{cases}
\]
For $\lambda\ge\varphi$ no finite bound holds.
\end{theorem}

\begin{proof}
\emph{Step 1. Degrees and a cover.}
Draw an edge $ab$ when $t_{ab}<\lambda$. If $a$ has $r$
distinct neighbors, each of their columns contains mass
$x_a-t_{ab}>x_a-\lambda$ outside row $a$. These pieces are
disjoint, so $r(x_a-\lambda)<x_a$ when $r>0$.
Since $x/(x-\lambda)$ decreases on $x>\lambda$,
\[
 r<\frac{x_a}{x_a-\lambda}\le\frac{\beta}{\beta-\lambda}.
\]
Thus row degrees are at most $k$, column degrees at most
$m$, and $1\le k\le m$. The ceilings implement strict
inequalities even at an integer endpoint.
For $\lambda\le1/3$ three disjoint edges are impossible.
Their three $t$'s would sum to at least one, since a cell
can match a coordinate of at most two of them. We handle
larger thresholds separately in Step 3 below. If no three
edges are disjoint,
by the bipartite
matching theorem there is a cover by at most two vertices.
Equivalently, start alternating paths from the unmatched rows
of a maximum matching, following unmatched edges to columns
and matched edges back to rows. Take the unreached rows and
the reached columns. Every edge is covered. No unmatched
column is reached, since that would give an augmenting path,
and each matched edge contributes exactly one vertex.

\emph{Step 2. A row and a column.}
For $k=1$ their total is at most $m+1$. Suppose $k\ge2$.
Reaching $k+m$ requires both full degrees and no edge
between the two covering vertices $a,b$. Write $x=x_a$,
$y=y_b$, $t=t_{ab}$. All $k$ columns adjacent to $a$ lie
outside column $b$, and all $m$ rows adjacent to $b$ lie
outside row $a$. Add the disjoint pieces separately to get
\[
       k(x-\lambda)<t,\qquad m(y-\lambda)<t,\qquad
       t\le \min(x,y).
\]
Consequently $k(\beta-\lambda)<y<m\lambda/(m-1)$.
Equality at either end cannot give $k+m$.

\emph{Step 3. Two vertices on the same side.}
First suppose $\lambda\le1/3$.
The two mismatch masses sum to at least one. A degree $r\ge2$
forces the corresponding mismatch mass to be less than
$r\lambda/(r-1)\le2\lambda$. Hence two degrees at least
two require $\lambda>1/4$. Two degrees at least three are
impossible since $3\lambda/2<1/2$. For $k=1$ one has
$\lambda\le\beta/2<1/4$, proving the bound $m+1$.
For $k\ge3$ the bound $m+2\le k+m-1$ suffices. If $k=2$,
the only total left to test is $m+2$, with degrees $m$ and
two. The mass inequalities now yield
\[
  2(\beta-\lambda)<1-2\lambda<\frac{m\lambda}{m-1}.
\]
The indicator is one whenever this configuration occurs.
A single covering vertex gives at most $m$ edges.

It remains to consider $1/3<\lambda<\varphi\le3/8$ and
$\beta\le4/9$. Now $k\ge4$, and two vertices on one side
cannot both have degree at least four since $4\lambda/3<1/2$.
Thus $m+3\le k+m-1$ suffices for such a cover. A mixed cover
was already handled in Step 2. If there are three disjoint
edges, there is still a cover by three vertices. Indeed four
disjoint edges would have total mismatch at least two, and
the alternating path argument applies to any matching size.

Fix any column $b$ and write $y=y_b$. Choose two disjoint
edges avoiding $b$ from the three. Let their rows have masses
$r_1,r_2$. The corresponding two columns have total mass at
most $y$. Each edge requires the sum of the incident marginal
masses to exceed $1-\lambda$, hence
$r_1+r_2>2(1-\lambda)-y$. The mass on all other rows is less
than $y+2\lambda-1$. Every other neighbor of $b$ uses more
than $y-\lambda$ of that mass. Consequently
\[
 \deg(b)<2+\frac{y+2\lambda-1}{y-\lambda}
   =3+\frac{3\lambda-1}{y-\lambda}
   \le\frac{3\varphi-1}{\varphi-\lambda}.
\]
The identical argument for rows uses $x_a\ge\beta>\varphi$.
The three covering vertices thus account for strictly fewer
than $3(3\varphi-1)/(\varphi-\lambda)\le
\varphi/(\varphi-\lambda)$ edges, giving at most $m$.

\emph{Step 4. Construction when $k\ge2$ and the indicator is one.}
Put $x=\beta$. Choose
\[
 \max\{\varphi,k(\beta-\lambda)\}< y
      <\min\{\beta,m\lambda/(m-1)\}.
\]
The interval is nonempty by the indicator, $\varphi<\beta$,
$k(\beta-\lambda)<\beta$ and $m(\varphi-\lambda)<\varphi$.
Use a distinguished row and column. Put $1-x$ at their
intersection, spread $x-y$ equally over $m$ other rows in
the distinguished column and put $y/(mk)$ in each of the
$m$ by $k$ remaining cells. The distinguished row has mass
$1-\beta$ and the distinguished column mass $1-y$.
Each other marginal is at most $\beta<1/2$.
Along the distinguished row, excluding the center, the
mismatch is $x-y/k<\lambda$. Along the distinguished column
it is $y-y/m<\lambda$. This gives all $k+m$ edges.

\emph{Step 5. Construction when the indicator vanishes.}
Put $x=\beta$, $y=\varphi$. Choose
\[
 \max\{(k-1)(x-\lambda),(m-1)(y-\lambda)\}<t<\lambda,
\]
possible since $k(x-\lambda)<x$ and $m(y-\lambda)<y$.
Use $m-1$ other rows and $k-1$ other columns. Place
$1-x-y+t$ at the center. Distribute $x-t$ uniformly below
it, $y-t$ uniformly to its right and $t$ uniformly over the
remaining rectangle. The entries are nonnegative and the
marginals obey the caps. Now the center contributes an edge.
The other mismatches on the two arms are
$x-t/(k-1)$ and $y-t/(m-1)$, both strictly below $\lambda$.
The total is $1+(k-1)+(m-1)$.

\emph{Step 6. The case $k=1$ and the endpoint.}
For $m=1$ put masses $1/2,1/2$ on a two by two diagonal.
The two off-diagonal pairs have zero mismatch. For $m\ge2$
use columns $0,1$. Put $\varphi/m$ in column $1$ in each of
$m$ rows. In column $0$ put $1-\beta$ and $\beta-\varphi$
in two further distinct rows. The first $m$ rows paired with
column $0$ have mismatch $\varphi-\varphi/m<\lambda$.
Pairing the row of mass $1-\beta$ with column $1$ gives
$\beta-\varphi\le\varphi/2<\lambda$. All caps hold.
Finally the same construction with an arbitrary number of
rows in place of $m$ gives unbounded counts for
$\lambda\ge\varphi$ by the first group of pairs alone.
\end{proof}

\begin{corollary}[Fixed pairs and moving height balls]\label{cor:pack10}
For fixed rational pairs the number with
$\limsup_X\ell_X(J(a,b))<\lambda$ is at most
$M_{\delta_B,\delta_F^+}(\lambda)$ for $0<\lambda<\delta_F^+$.
The same bound holds for the ordinary upper density. Both
bounds are best possible within the comparison class with the
Fermat budget $C_+$ in place of $C_*$ in
Proposition~\ref{prop:jointmodels}.

For varying pairs fix $\varepsilon>0$. In each row of the
following table let $0<\lambda<\varphi$. For all sufficiently
large $X$ at most $M_{\beta,\varphi}(\lambda)$ pairs with
$\max(H(a),H(b))\le h$ have the indicated proportion at most
$\lambda-\varepsilon$.
\[
\begin{array}{c|c|c}
 (\beta,\varphi)&\text{height restriction}&\text{proportion}\\ \hline
 (\delta_B,\delta_F^+)&h=o(Y)&
 \displaystyle\frac{\sum_{Y<p\le X,\ p\in J(a,b)}(\log p)/p}
                      {\log(X/Y)}\\[5pt]
 (1367/5000,23158/100000)&h=o(X)&
 \displaystyle\frac{J_X(a,b)}{\pi(X)}
\end{array}
\]
In the first row $Y\to\infty$ and $X/Y\to\infty$.
\end{corollary}
\begin{proof}
Both choices satisfy the parameter inequalities of
Theorem~\ref{th:pack10}. For fixed pairs select a finite
family of alleged violations and discard primes dividing
denominators or nonzero cross differences of distinct
labels on the same side. At every remaining prime there is
at most one match on either side. Record the label of each
match, using a residual label in the absence of a match.
With normalized weights $1/p$ pass to a convergent subsequence
of the finite array. By Theorem~11.4\,\cite{P07}
and Corollary~12.4\,\cite{P07} each specified row or column obeys its cap
in the limit. Split a residual row equally into two copies
and likewise for a residual column. This enforces the caps
there too, leaving all specified mismatches unchanged.
A strict upper density violation remains strict in this
limit. Theorem~\ref{th:pack10} gives the assertion. Partial
summation as in Theorem~\ref{th:jointupper} gives the
ordinary statement. Assign distinct rational labels to the
constructed tables and use the bounded discrepancy allocation
of Proposition~\ref{prop:jointmodels}. Each cell then has
both densities equal to its prescribed mass.

For the moving assertion suppose a sequence of failures
exists. Choose only $M_{\beta,\varphi}(\lambda)+1$ witnesses
at each failure. On a subsequence the pattern of repeated
coordinates is the same, since it is a pair of partitions of
a fixed finite set. For two unequal rational labels $u/v,w/z$
the nonzero integer $uz-wv$ has logarithmic size at most
$2h+\log 2$. A denominator has logarithmic size at most $h$.
Thus the total deleted weight in the window before normalization
is $O((1+h)/Y)$, by bounding $1/p$ by $1/Y$. For the ordinary
prefix, delete at most
\[
    \pi(\sqrt X)+O((1+h)/\log X)=o(\pi(X))
\]
primes by counting large prime divisors of the product.
The prime number theorem and partial summation give total
window weight $(1+o(1))\log(X/Y)$. Hence the limiting array
is a probability table also in these two cases. The moving
bounds in Theorems~11.4\,\cite{P07}, A\,\cite{P07}, Corollary~12.4\,\cite{P07} and the
ordinary Bernoulli bound above give its specified marginal
caps. Each selected mismatch is at most
$\lambda-\varepsilon<\lambda$ in the limit. Splitting the
residual labels as before gives a contradiction. This uses
only finitely many witnesses even when the height ball
itself grows very rapidly.
\end{proof}

Here are some values for $(\delta_B,\delta_F^+)$.
\[
\begin{array}{c|rrrrrrr}
 \lambda&0.177&0.20&0.25&0.275&0.30&0.34&0.35\\ \hline
 k&1&1&2&3&3&6&7\\
 m&1&2&3&4&6&22&60\\
 M&2&3&5&6&9&27&66
\end{array}
\]
In particular the upper relative logarithmic density is at
least $\delta_F^+/2=0.1779475$ outside at most two pairs.
At $0.30$ we have $3(\delta_B-0.30)<6(0.30)/5$.
Thus the improvement from $32$ to $9$ uses the stronger
marginal estimate as well as the two-degree argument.
The script \texttt{packing.py} checks rational tables,
including endpoints at integer degree ratios.

These are bounds on the \emph{number} of pairs. In particular
they assign no lower density to the pair $(0,0)$.

\subsection{Conjectures for the arithmetic sequences}

We return to $b_p=B_{p-3}$ and $f_p=q_p(2)$ in $\mathbb F_p$.
The following assertions remain conjectural in this work.
The first is deliberately restricted to the two zero targets.

\begin{conjecture}[Simultaneous exceptions at zero]\label{conj:jointzero}
There exist $\varepsilon>0$ and $X_0$ such that for every
$X\ge X_0$,
\[
 \#\{5<p\le X:\ p\text{ prime},\ B_{p-3}\not\equiv0\bmod p,\
                         2^{p-1}\not\equiv1\bmod p^2\}
       \ \ge\ \varepsilon\pi(X).
\]
\end{conjecture}

\begin{conjecture}[Simultaneous exceptions at fixed targets]
\label{conj:jointfixed}
For every $(a,b)\in\mathbb Q^2$ there is a constant
$\varepsilon(a,b)>0$ such that
\[
                \liminf_{X\to\infty}J_X(a,b)/\pi(X)
                     \ge\varepsilon(a,b).
\]
\end{conjecture}

\begin{conjecture}[Density one for a fixed target]
\label{conj:onefixed}
For each of $\xi_p=b_p$ and $\xi_p=f_p$ and every fixed
$c\in\mathbb Q$ one has
\[
                     \lim_{X\to\infty} E(X,c)/\pi(X)=1.
\]
\end{conjecture}

\begin{conjecture}[Uniform density one for targets of small height]
\label{conj:onemoving}
For each of the same two sequences and every function
$\eta(X)>0$ with $\eta(X)\to0$ and $\eta(X)X\ge\log3$,
\[
      \lim_{X\to\infty}
        \sup_{\substack{c\in\mathbb Q\\ H(c)\le\eta(X)X}}
            \frac{\pi(X)-E(X,c)}{\pi(X)}=0 .
\]
\end{conjecture}

The last formulation counts undefined comparisons in the
complement. Their contribution is uniformly negligible. For
$c=h/k$ the prime divisors of $k$ below $\sqrt X$ number at
most $\pi(\sqrt X)$, while those at least as large number at most
$2\log k/\log X$. The sum is $o(\pi(X))$ under the stated
hypothesis. The supremum formulation is equivalent to convergence
to one along every sequence $c_X$ with $H(c_X)=o(X)$.
Indeed one may take $\eta(X)=H(c_X)/X$ in one direction.
In the other, failure along a subsequence would give witnesses
in finite nonempty height balls, completed by the zero target
off that subsequence.

Conjecture~\ref{conj:onemoving} implies
Conjecture~\ref{conj:onefixed}. If both individual density-one
statements hold, then simultaneous exceptions also have density
one in the corresponding range. In fact, writing $E_B,E_F$ for
the two exception counts, one has
\[
 0\le\pi(X)-J_X(a,b)\le
          \big(\pi(X)-E_B(X,a)\big)+\big(\pi(X)-E_F(X,b)\big).
\]
This proves in particular the implication from
Conjecture~\ref{conj:onefixed} to Conjecture~\ref{conj:jointfixed},
which contains Conjecture~\ref{conj:jointzero}. The upper density
result of Theorem~\ref{th:jointupper} does not settle any of these
lower density assertions. Proposition~\ref{prop:jointmodels}
shows why the separate scalar estimates alone cannot do so.

\subsection{A bound for joint matches and a two-pair alternative}
\label{sec:r13joint}

We now use the two arithmetic sequences in a single determinant.
For $a,b\in\mathbb Q$ let $C(a,b)$ consist of primes $p>5$ for
which both comparisons are defined and
$b_p=a$, $f_p=b$ in $\mathbb F_p$. A bound for this set has
a consequence for $J$ at two different pairs. Consider a prime
at which all four comparisons are defined. If it belongs to
neither simultaneous exception set, it must match a coordinate
of each pair. This observation will let us use information
beyond the two marginal bounds.

\begin{theorem}[Joint matches]\label{th:r13match}
Define
\[
 w(x)=\max\{0,\min(23x/12-4,4-x/12)\},\qquad
 A=\int_0^{48} w(x)\,dx=\frac{1936}{23},\qquad
 C_0=\frac{1759}{48}.
\]
For any $m\to\infty$ and $\max(H(a),H(b))=o(m)$,
\begin{equation}\label{eq:r13match}
    \frac1m\sum_{p\in C(a,b)} w(p/m)\log p
                    \le C_0+o(1).
\end{equation}
In particular $2C_0<A$.
\end{theorem}

\begin{proof}
We use integral $m$ first. The kernel is Lipschitz and is supported
on $[48/23,48]$, so rounding $m$ down changes the normalized sum
by $o(1)$ by the prime number theorem.

\emph{Step 1. The two residue classes for cubic sums.}
Put $L_d=\sum_{1\le j<p/d}j^{-3}$ in $\mathbb F_p$.
For $n=p-3$ the Bernoulli calculation preceding
(3.3)\,\cite{P07} applies also to $d=2,6$ since
$p\equiv\pm1\pmod d$. The multipliers of $B_n$ in
$B_n(1/2),B_n(1/3),B_n(1/4)$ are $7,13,28$, respectively.
The distribution relation at $6$ gives
\[
 2B_n(1/6)=(216-1-2\cdot13-7)B_n=182B_n
              \quad\text{in }\mathbb F_p.
\]
Subtract $B_n$ and divide by $n\equiv-3$ to obtain
\[
              (L_2,L_3,L_4,L_6)=(-2,-4,-9,-30)b_p.
\]
Thus on the interval $(p/3,p/2)$ the cubic sum on even integers
is $(L_4-L_6)/8=21b_p/8$, and the sum on odd integers is
$L_2-L_3-21b_p/8=-5b_p/8$.

\emph{Step 2. The rational matrix and its size in characteristic zero.}
Take
\[
  u=\lceil3m/4\rceil,\qquad v=2m-u,\qquad
  \mathcal D=\{2,4,\ldots,2u\}\cup\{1,3,\ldots,2v-1\}.
\]
Use both orders $1,2$ at every shift $s\in\mathcal D$.
The resulting matrix $K$ has size $n_0=4m$. In the partial
fractions defining $K_m$ in Section~3\,\cite{P07}
use $\delta=2$, $(\alpha,\beta)=(1/3,1/2)$ and replace the
endpoint difference at each pole by
\begin{equation}\label{eq:r13data}
 T_{s,k}=G_{s,k}-2b\,{\bf1}_{s\ {\rm odd}}{\bf1}_{k=1}
        +\lambda_s a\,{\bf1}_{k=3},\qquad
 \lambda_s=
 \begin{cases}21/4&s\text{ even},\\-5/4&s\text{ odd},\end{cases}
\end{equation}
where $G_{s,k}=F_{s,k}(1/2)-F_{s,k}(1/3)$. The entry is
$\sum_{s,k}\gamma_{s,k}T_{s,k}$. The factors in the cubic
correction are twice the two multipliers in Step 1.

For clarity, the corank argument of Theorem~11.1\,\cite{P07}
works on these unequal lists. With
$D(z)=\prod_{s\in\mathcal D}(z-s^2)^2$, use the jets
(11.1)\,\cite{P07} of length four with the data
\eqref{eq:r13data}. The basis and residue calculations in
Steps 1 and 2 of that theorem use only distinct positive shifts.
If the corank were at least five, the kernel description there
would therefore give polynomials $P,Q$ with $Q\ne0$,
$\max(\deg P,\deg Q)\le n_0-5$, such that
\[
  P(t^2)-\Phi(t)Q(t^2)\equiv0\pmod{(t\mp s)^4}
                           \qquad(s\in\mathcal D)
\]
at both signs. Translation by two preserves the two corrections
in \eqref{eq:r13data}. Hence the difference of the jets at
$s+2$ and $s$ is the expansion through degree three of
\[
 R(t)=\frac1{t+1/2}+\frac1{t+3/2}
              -\frac1{t+1/3}-\frac1{t+5/3}.
\]
There are $2m-2$ positive shifts with a successor and as many
reflected points $-s-2$. Clearing the four denominators in
\begin{align*}
 &P((t+2)^2)Q(t^2)-P(t^2)Q((t+2)^2)\\
 &\hspace{32mm}{}-R(t)Q((t+2)^2)Q(t^2)
\end{align*}
gives a polynomial of degree at most $4(n_0-5)+3=4n_0-17$
by cancellation of the leading terms. Its zeros have total
multiplicity at least $8(2m-2)=4n_0-16$. It must vanish
identically. Yet the sum of the residues of $R$ on
$-1/2+2\Z$ is one, whereas every rational difference with
step two has residue sum zero there. Thus $K$ has a nonzero
minor of size $n_0-e$ with $0\le e\le4$.

\emph{Step 3. Denominators and the upper bound.}
For each shift put
\[
 D_s=2L(M_s),\qquad
 M_s=\begin{cases}
 \max(3s,s+2v)&s\ \text{even},\\
 \max(2s,s+2u)&s\ \text{odd}.
 \end{cases}
\]
Here $L$ denotes the least common multiple of Section~3\,\cite{P07}.
Scale a label $(s,j)$ on each side by $D_s^j$ and multiply each
row also by $4k_a k_b$, where $k_a,k_b$ are the two denominators.
These factors clear the entries. Indeed Step 1 of
Theorem~12.3\,\cite{P07} shows that each nonzero pole difference
divides both corresponding clearing factors $D_s$
and that $D_s^kG_{s,k}$ is integral. Each order reduction consumes
one difference factor. At a pole of order $k$ at least $k$
factors for its own endpoint can be reserved by the splitting
argument of Section~3\,\cite{P07}. The extra row
factor clears the two corrections.

Let $\Delta$ be the integer minor on the rows and columns selected
in Step 2 after scaling. The endpoint sums and the unshifted
partial fraction coefficients grow at most polynomially in $m$.
The corrections and the extra row factor contribute
$O(m(H(a)+H(b)))=o(m^2)$ to the logarithmic upper bound.
The two orders now contribute $1+2=3$ times the cost in
Step 1 of Theorem~12.3\,\cite{P07}. Bounding the retained
scalings by all scalings gives
\begin{align}
 \log|\Delta|
 &\le\left(3\left(8(3/4)^2+5(5/4)^2\right)+o(1)\right)m^2
       =\left(\frac{591}{16}+o(1)\right)m^2.
 \label{eq:r13up}
\end{align}

\emph{Step 4. A finite sum with both kinds of singularity.}
For a prime $2m<p\le48m$ at which both targets are defined,
let
\[
 l=\min(2m,(p-1)/2),\qquad
 u'=\min(u,\lfloor l/2\rfloor),\qquad v'=l-u'.
\]
Retain the first $u'$ even and $v'$ odd shifts, each with both
orders. These lists fit since $u'\le u$ and if $u'<u$ then
$v'=\lceil l/2\rceil\le m\le v$. For large $m$,
$u'\le v'\le2u'$ by $v\le2u$ in the case $u'=u$, and by
the definitions of the floor and ceiling otherwise. Thus every retained even shift is below
$p/2$ and every retained odd shift is below $2p/3$. A sum of
two shifts of opposite parity is at most $2l-1<p$. A sum within
a parity is even and below $2p$. Differences between distinct
poles are therefore units.

Write $S=2\Z\cap(p/3,p/2)$, so $|S|=p/12+O(1)$. Define
\[
 y_t=\begin{cases}
 t-p/3,&t\text{ is a retained even shift},\\
 t-p/2,&\text{otherwise}.
 \end{cases}
\]
A node at a retained even shift cannot equal $p-s$ for a retained
odd shift $s$ by the opposite-parity sum bound. At a joint match
we claim that the unscaled entries on the retained lists satisfy
\begin{equation}\label{eq:r13shift}
 K_{(s,j),(r,h)}-
   \sum_{t\in S}E_{s,j}(y_t)O_{r,h}(y_t)\in p\Zp.
\end{equation}

Here is the calculation with these arguments. In an unshifted
sum define $Z_k(x)=x^{-k}$ on integers prime to $p$ and zero
on multiples of $p$. Translate the two terms of $O_{s,k}$
on $S$ by $s$ and $-s$, using $Z_k$ for both reciprocal powers.
The result equals
\[
 (1-(-1)^k)\!
 \sum_{\substack{p/3<j<p/2\\j\equiv s\bmod 2}} j^{-k}
                       +B_2-B_3,
\]
where, for $d=2,3$,
\[
 B_d=\sum_{\substack{p/d<h<p/d+s\\h\equiv s\bmod2}}Z_k(h)
      +(-1)^k\!
       \sum_{\substack{p/d-s<h<p/d\\h\equiv s\bmod2}} Z_k(h).
\]
Substitute $p=dQ+\epsilon$, with $Q$ even and
$\epsilon=\pm1$, and $h=Q+\epsilon i$.
Then $h-p/d=\epsilon(i-1/d)$. At a unit the sign in the
second sum turns $h^{-k}$ into $|i-1/d|^{-k}$ modulo $p$.
The omitted terms are as follows.
\[
\begin{array}{c|c|c|c|c}
  \text{shift}& d& h & F_{s,k}(1/d)-B_d\pmod{p\Zp}
                 &\text{node in }S\\ \hline
 s\text{ even},\ s>p/3&3&0&(3/p)^k&s\\
 s\text{ odd},\ s>p/2&2&p&(2/p)^k&p-s
\end{array}
\]
Indeed for $d=3$ the upper limit is below $p$ and zero
requires even parity. For $d=2$ the bounds permit zero or
$p$ only when $s>p/2$, which forces odd parity. In all other
cases $F_{s,k}(1/d)-B_d\in p\Zp$.

Restore the missing terms in $B_2-B_3$ by using $y_t$.
At the lower node $t=s$ the polar term is
$-(-1)^k(-p/3)^{-k}=-(3/p)^k$. At the upper node $t=p-s$
it is $(p/2)^{-k}=(2/p)^k$. All unit terms are unchanged
modulo $p$. Consequently the sum of $O_{s,k}(y_t)$ agrees
with $G_{s,k}$ plus the displayed interior sum with its factor,
up to an element of $p\Zp$. Combine these identities with the
integral partial fraction coefficients. The even orders have no
interior term. For order one the coefficients sum to zero,
so (3.2)\,\cite{P07} gives exactly the simple-pole
correction of \eqref{eq:r13data}. Order three gives the cubic
correction by Step 1. This proves the asserted congruence
with the arguments $y_t$.

\emph{Step 5. Two-sided extraction.}
For the retained lists first use the scalings $D'_s$ obtained
with $u',v'$ in place of $u,v$. The only shifts at which
$p\mid D'_s$ are the two types in the table. Indeed the
opposite-parity bounds $s+2v'$ or $s+2u'$ are at most
$2l<p$, and $3s$ on even shifts and $2s$ on odd shifts
are below $2p$. At each indicated shift $v_p(D'_s)=1$.
Thus with the $D'_s$ scalings every evaluation in Step 4 is
integral. The rank of the retained scaled block at a joint
match is at most $|S|$ modulo $p$.

For $p>4m$ the retained lists are the full lists. At every
shift in the table, remove units so the scaled functions are
$pP_{s,1},p^2P_{s,2}$, where $P=E$ or $O$. Replace the pair by
\[
                  pP_{s,1},\qquad pP_{s,2}-dP_{s,1}.
\]
This divides the determinant by $p$ on each side per indicated
shift. We justify the integrality of the changed matrix even
away from a joint match. Temporarily specialize the two targets
to integer lifts of the actual residues at $p$. Step 4 applies
to these lifts. At the singular node the two polar terms of
$P_{s,1},P_{s,2}$ have the form
$\sigma d/p,\sigma d^2/p^2$ with the same sign $\sigma$
for both orders. At the lower node the signs for $E,O$ are
$+,-$ and at the upper node they are $+,+$. Thus the new
evaluations are integral there and also at every other node.
All changes expressed in the original unscaled functions
have integral coefficients. Hence the error in Step 4 remains
in $p\Zp$, even at intersections of changed rows and columns.
Returning to $a,b$ changes the unscaled entries by elements
of $\Zp$ since all differences of poles are units and both
targets are defined. These changes remain integral after the
same transformations and lie in $p\Zp$ at a joint match.
The transformed matrix is therefore integral in all cases and
has rank at most $|S|$ at a joint match.

Let $h_p$ count the shifts in the table for $p>4m$. Then
\[
        2h_p=2(u-p/6)_++2(v-p/4)_++O(1).
\]
Undoing each transformation on one side gives a matrix of
rank deficiency one on that pair modulo $p$. The minor argument
of Theorem~11.3\,\cite{P07} now gives
\[
 v_p(\Delta)\ge 2h_p+
       {\bf1}_{p\in C(a,b)}(4m-p/12)_+-O(1).
\]
In detail, a minor of size $n_0-e$ loses at most $e$ powers
from each of the two outside factors, and at most $e$ from
the rank deficiency of the middle matrix. The chosen $e$ is
at most four.

For $2m<p\le4m$ at a joint match, restore the original
scalings on the retained block. They are multiples of the
smaller scalings and cannot increase its rank. Restoring
the remaining $4m-2l$ rows and as many columns adds at most
$2(4m-2l)$ to the rank. Thus
\[
 v_p(\Delta)\ge(4l-4m-|S|)_+-e
               =(23p/12-4m)_+-O(1).
\]

\emph{Step 6. The cost after extraction.}
Primes dividing $k_a k_b$ have total logarithmic weight $o(m)$,
so dropping them from the unconditional extraction costs
$o(m^2)$. The prime number theorem gives
\begin{align*}
 \lim_{m\to\infty}\frac1{m^2}
   \sum_{\substack{4m<p\le48m\\p\nmid k_a k_b}}2h_p\log p
 &=\int_4^{48}\!
       \big(2(3/4-x/6)_++2(5/4-x/4)_+\big)\,dx\\
 &=\frac{(9/2-4)^2}{6}+\frac{(5-4)^2}{4}=\frac7{24}.
\end{align*}
The two additional weights at the matches give $mw(p/m)$
up to bounded error per prime. Summing the valuation bounds
and subtracting $7/24$ from $591/16$ in \eqref{eq:r13up}
gives $C_0$. Finally the support of $w$ has length $48-48/23$
and the peak at $4$ has height $11/3$. Its triangular area
is $A$ as stated.
\end{proof}

\begin{corollary}[Avoiding one or two points]\label{cor:r13points}
For $q=1,2$ take at most $q$ rational pairs with all logarithmic
heights $o(X)$. Count primes $5<p\le X$ at which all coordinates
are defined and $(b_p,f_p)$ equals none of the specified points
modulo $p$. The lower limit of the proportion among all primes
is at least $\kappa_q$ in the table. For fixed points the lower
relative logarithmic density is at least $\tau_q$.
\[
\begin{array}{c|cc}
 q&\kappa_q&\tau_q=1-qC_0/A\\ \hline
 1&629652/1560163&52471/92928\\
 2&72084/1002595&6007/46464
\end{array}
\]
The bound $\tau_q$ also holds on the weighted windows of
Theorem~11.4\,\cite{P07} with all heights $o(Y)$.
\end{corollary}

\begin{proof}
Denote the union of the specified match sets by $D_X$. Sum
\eqref{eq:r13match} over the points and use nonnegativity.
For a window $(Y,X]$, integrate this inequality for
$Y/48\le m\le23X/48$ against $dm/m$. Each prime in the
window contributes its full weight since
\[
        \int_{p/48}^{23p/48} w(p/m)\,\frac{dm}{m^2}
              =\frac{A}{p}.
\]
The right side is at most $(qC_0+o(1))(\log(X/Y)+\log23)$.
The error is uniform by the height assumption. The argument
of Theorem~11.4\,\cite{P07} gives both logarithmic assertions,
including the negligible cost of undefined comparisons.

For the ordinary proportion use the following geometric
combination of the scale inequalities. Put
\[
 G(t)=w(48t),\quad r=1/12,\quad B=1-r,\quad
 \omega=qC_0/96-1/23,\quad
 \alpha=B\frac{1-\omega}{1+\omega},\quad Y_0=B+\alpha.
\]
The following values give the necessary order of the breakpoints.
\[
\begin{array}{c|cc}
 q& \alpha/Y_0 &1/Y_0\\ \hline
 1&70135/211968&141833/194304\\
 2&14839/105984&91145/97152
\end{array}
\qquad
 r<\alpha/Y_0<12/23<1/Y_0<1.
\]
On any sequence of cutoffs giving the upper limiting match
proportion, take a weak limit of
$X^{-1}\sum_{p\in D_X,\ p\le X}(\log p)\,\delta_{p/X}$.
The prime number theorem gives a limiting density $0\le f\le1$
on $[0,1]$ as in Section~11.3\,\cite{P07}. The total
mass equals the limiting ordinary proportion. Indeed replacing
$\log p$ by $\log X$ changes the normalized sum by at most
$X^{-1}(\pi(X)\log X-\sum_{p\le X}\log p)=o(1)$.
Taking $m=dX/48$ for each fixed $d>0$ gives
\[
          \int_0^1 G(t/d)f(t)\,dt\le d q C_0/48.
\]
Use $d_j=Y_0r^j$ for $j\ge0$ and set
$F(t)=Y_0(4B)^{-1}\sum_{j\ge0}G(t/d_j)$. Then
\begin{equation}\label{eq:r13dual}
 \int_0^1 f(t)\,dt\le
 \frac{Y_0}{4B}\frac{q C_0}{48}\sum_{j\ge0}d_j
           +\int_0^1(1-F(t))_+\,dt .
\end{equation}
This follows by splitting $f=Ff+(1-F)f$ and summing
nonnegative integrals.

To evaluate the right side let $f_0$ indicate
$\bigcup_{j\ge0}[\alpha r^j,r^j]$. On $[Y_0r,1]$ one has
$F(t)=(Y_0-t)/B$, smaller than one exactly when $t>\alpha$.
On $[Y_0r^{j+1},Y_0r^j]$ for $j\ge1$ put $v=t/d_j$. Since
$r^2<1/23$ the only possible terms are
\[
 F(t)=\frac{Y_0}{4B}\big(G(v)+G(rv)\big)
 =\frac{Y_0}{B}
   \begin{cases}1-v,&r\le v\le12/23,\\
                 Bv,&12/23\le v\le1.
   \end{cases}
\]
Thus $F(t)<1$ precisely for $\alpha/Y_0<v<1/Y_0$ in each
such interval. Up to endpoints $f_0={\bf1}_{F<1}$ on $(0,1]$.

For every $j\ge0$, set $z=1/Y_0$. On substituting $t=d_j s$
only the two intervals with indices $j,j+1$ of $f_0$ contribute.
Indeed $\alpha z>r$, $rz>1/23$, $\alpha rz<1/23$ and
$r^2z<1/23$. Hence
\begin{align*}
 \frac1{d_j}\int_0^1 G(t/d_j)f_0(t)\,dt
  &=\int_{\alpha z}^{z}4(1-s)\,ds+
              \int_{1/23}^{rz}4(23s-1)\,ds\\
  &=4(1-\alpha)z-2(1-\alpha^2)z^2+46(rz-1/23)^2\\
  &=2\big(1/23+2(B-\alpha)z-(B^2-\alpha^2)z^2\big)\\
  &=2\left(1/23+\frac{B-\alpha}{B+\alpha}\right)=qC_0/48 .
\end{align*}
In the third line $1-23r^2=B^2$. Consequently the right
side of \eqref{eq:r13dual} equals $\int_0^1 f_0=(1-\alpha)/B$.
This evaluation needs equality only at the chosen geometric
scales. The complement has lower limit at least
$(\alpha-r)/B=\kappa_q$ after discarding the $o(\pi(X))$
primes dividing denominators.
\end{proof}

\begin{theorem}[Two distinct pairs]\label{th:r13two}
For any two distinct rational pairs $(a,b),(a',b')$ allowed to
vary with $X$ with all heights $o(X)$, one has
\[
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\in J(a,b)\cup J(a',b')\}}{\pi(X)}
                 \ge\frac{72084}{1002595}>0.07189 .
\]
For fixed pairs the lower relative logarithmic density of the
union is at least $6007/46464>0.12928$. The latter bound also
holds with the window hypotheses in Corollary~\ref{cor:r13points}.
\end{theorem}

\begin{proof}
Discard the primes dividing any denominator or any nonzero
cross difference in a single coordinate. As in
Corollary~\ref{cor:pack10} these have negligible mass even
for the indicated moving pairs. When the two coordinates
differ on both sides, failure of both simultaneous exceptions
means that the prime matches one coordinate of each pair.
It cannot match both first coordinates or both second
coordinates. Consequently
\[
  p\notin J(a,b)\cup J(a',b')
       \quad\Longleftrightarrow\quad
  p\in C(a,b')\cup C(a',b).
\]
Apply Corollary~\ref{cor:r13points} with $q=2$.
If the first coordinates coincide, every Bernoulli exception to
the common first coordinate belongs to the union, since at most
one second coordinate can match. If the second coordinates
coincide, use Fermat exceptions in the same way. In either case
the individual bounds of Theorems~A\,\cite{P07},
11.4\,\cite{P07} and Corollary~12.4\,\cite{P07} are stronger.
For moving pairs each of these three cases can be treated
on its own subsequence.
\end{proof}

For any $h=o(X)$ and any fixed $\varepsilon>0$, at all sufficiently
large cutoffs at most one pair of heights at most $h$ satisfies
\[
           J_X(a,b)/\pi(X)<36042/1002595-\varepsilon .
\]
Indeed two such witnesses along a sequence of cutoffs would
contradict Theorem~\ref{th:r13two} by the union bound.
Among fixed pairs at most one has upper relative logarithmic
density below $6007/92928>0.06464$. If a fixed pair has
ordinary upper density zero, every other fixed pair has
ordinary lower density at least $72084/1002595$.
In particular the possibility of two pairs both having upper
density zero, allowed by the marginal comparison, is excluded
for the arithmetic sequences. The possible exceptional pair
can still depend on the cutoff in the moving assertion.
This does not give a positive lower density at a specified pair,
including $(0,0)$, and leaves Conjectures~\ref{conj:jointzero}
and~\ref{conj:jointfixed} unresolved.

\subsection{Three thresholds using the cell bound}
\label{sec:r13packing}

The limiting probability tables of Corollary~\ref{cor:pack10}
now have a third constraint. With $\beta=\delta_B$,
$\varphi=\delta_F^+$ and $\gamma=C_0/A$, each specified cell
has mass at most $\gamma$, by Corollary~\ref{cor:r13points}.
In particular $\gamma=40457/92928<1/2$. Write
$\tau=1-\gamma=52471/92928$.

\begin{theorem}\label{th:r13packing}
For fixed rational pairs, the number for which the upper relative
logarithmic density of $J(a,b)$ is strictly less than $\lambda$
has the following upper bounds.
\[
\begin{array}{c|ccc}
 \lambda &(1-2\gamma)/2&\tau/3&3/10\\ \hline
 \text{number of pairs}&1&2&7
\end{array}
\]
The same bounds apply to the ordinary upper density. In particular
the first two thresholds exceed $6.46\%$ and $18.82\%$.
For the weighted windows of Corollary~\ref{cor:pack10}, take
heights $o(Y)$ and replace the strict threshold by
$\lambda-\varepsilon$ with $\varepsilon>0$ fixed. The same
bounds then hold at every sufficiently large cutoff.
The three counts are sharp in the comparison class given by the
two marginal scale bounds with the improved Fermat budget and
the joint bound \eqref{eq:r13match}.
\end{theorem}

\begin{proof}
Use the finite witness and subsequence argument of
Corollary~\ref{cor:pack10}. Splitting each residual label into
three copies of equal conditional masses ensures the new cell
cap on all residual cells. For the specified cells the window
or fixed logarithmic assertion of Corollary~\ref{cor:r13points}
gives the cap directly, since the discarded mass tends to zero.
The ordinary upper density assertion follows by partial
summation. We prove the bounds for a finite table as above.

The first count follows from the crossed-pair argument of
Theorem~\ref{th:r13two}, since the two crossed cells together
weigh at most $2\gamma$. For the other two counts draw an edge
where $t_{ab}<\lambda$ in the notation of Theorem~\ref{th:pack10}.
Three disjoint edges are impossible, since $3\lambda<1$.
For a cover consisting of one row $a$ and one column $b$, put
$x=x_a$, $y=y_b$, $t=t_{ab}$. The central cell has mass
$1-x-y+t$, so
\begin{equation}\label{eq:r13cell}
 t\le x+y-\tau.
\end{equation}
If $r$ edges on the row and $s$ on the column are away from
the center, the disjoint pieces in Step 2 of
Theorem~\ref{th:pack10} give
\[
                r(x-\lambda)<t,\qquad s(y-\lambda)<t
\]
whenever both $r,s$ are positive. Since $t\le y$, the first
inequality with $r\ge1$ gives $x<y+\lambda$.

For $\lambda=\tau/3$ the degree bounds are one on rows and
two on columns. Three edges would have to consist of a
two-edge column and a separate edge, because the rows have
degree at most one and three disjoint edges are impossible.
Use that column and the row of the separate edge as the cover.
Then $r=1$, $s=2$, and
\[
 2(y-\lambda)<t\le x+y-\tau<2y+\lambda-\tau.
\]
This would give $3\lambda>\tau$.

For $\lambda=3/10$ the row and column degree bounds are three
and six. A cover by two rows accounts for at most six edges.
For a cover by two columns, a degree of at least three forces
the corresponding mismatch mass below $3\lambda/2=0.45$.
Two such degrees are impossible since the two mismatch masses
sum to at least one. Thus eight edges would require degrees
six and two, which force the two masses below
$6\lambda/5=0.36$ and $2\lambda=0.60$, again impossible.
In a mixed cover, eight or more edges require $r\ge2$ and
$s\ge4$. Indeed if the center is present, $r\le2$, $s\le5$
and both maxima are necessary. Otherwise $r\le3$, $s\le6$
and $r+s\ge8$. Adding the two strict inequalities and using
\eqref{eq:r13cell} gives
\[
    (r-2)(x-\lambda)+(s-2)(y-\lambda)<4\lambda-2\tau.
\]
The left side is at least $2(\varphi-\lambda)$, which is
greater than $4\lambda-2\tau$ by substitution. This proves
the upper bounds.

Here are three tables verifying sharpness in the stated
comparison class. At the first threshold a single zero
mismatch is obtained by placing mass $1/4$ in each of
$(0,1),(0,2),(1,0),(2,0)$. At the second threshold put
$\gamma$ in the two off-diagonal cells of a two by two table
and $(1-2\gamma)/2$ in the two diagonal cells. Each diagonal
pair has mismatch $(1-2\gamma)/2$. This also proves that the
first threshold cannot be increased while retaining the
bound of one. To see the corresponding assertion for the
second threshold put $h=\tau/3$ and use
\[
       \begin{pmatrix}\gamma&0\\h/2&h\\h/2&h\end{pmatrix}.
\]
Its upper right pair and the last two pairs of the first
column have mismatch $h$. The row maximum is $\gamma$ and
the column maximum is $1-2h\le1-\varphi$.

For the last threshold use the six by two table with first
row $(0.428,0.072)$ and each of the next five rows
$(0.0432,0.0568)$. The largest row, column and cell masses
are $0.5,0.644,0.428$, respectively. The first two mismatches
are $0.284,0.216$, and the last five mismatches in the first
column are $0.356-0.0568=0.2992$. This gives seven edges.

Each displayed distribution obeys all three caps. Assign
distinct rational labels to the rows and to the columns and
use the bounded discrepancy construction in
Proposition~\ref{prop:jointmodels}. For a moving point, a
fixed cell with at least one different coordinate can match
only on prime divisors of the corresponding nonzero cross
difference. Their total logarithmic weight is $o(m)$ at
height $o(m)$. A cell equal to the target gives at most
$\gamma A=C_0$ after normalization in \eqref{eq:r13match},
by partial summation. The same verification for rows and
columns is the one in Proposition~\ref{prop:jointmodels}.
This proves the stated comparison sharpness.
\end{proof}

Even the joint estimate leaves an obstruction to a lower density
argument based solely on these three scale inequalities. In Step 2
of Proposition~\ref{prop:jointmodels} assign the following four
pairs cyclically in prime order in block $j$,
\[
 (a_j,b_j+1),\quad(a_j,b_j+2),\quad
 (a_j+1,b_j),\quad(a_j+2,b_j).
\]
Choose the cutoffs there to control the heights of all the new
labels. Each marginal atom now occupies at most two of the four
classes, and each joint atom occupies at most one. For the joint
weight, $[48m/23,48m]$ meets at most two blocks for all large $m$.
Within either block the count in a prescribed class on any
subinterval differs from a quarter of the count by at most one.
The total variation of $w(p/m)\log p$ on the support is
$O(\log m)$. Partial summation and the same cross difference
estimate as above therefore bound the left side of
\eqref{eq:r13match} by $A/4+o(1)<C_0$. The two marginal
bounds follow with a factor of one half as before. For every
fixed pair $(a,b)$ the blocks indexed by $(a,b)$ have no
simultaneous exceptions, whereas all primes above five in the
blocks indexed by $(a+2,b+2)$ are simultaneous exceptions
once the denominators are units. The possible positive
differences are drawn from $2,3,4$. The growth of the cutoffs
again gives lower density zero and upper density one for every
fixed pair in both senses. The exceptional pair can move between
blocks, in agreement with Theorem~\ref{th:r13two}.

\subsection{Isolated poles and a simultaneous bound for a cell and its row}
\label{sec:r14prime}

Some of the extractions in Step 5 of Theorem~\ref{th:r13match}
survive even when the prime is too small for the full list of
poles to be distinct. The relevant condition concerns only the
pole being changed. In addition, a correct Bernoulli comparison
by itself gives a rank bound on the same determinant.

For the notation of Theorem~\ref{th:r13match}, let $C_B(a)$
denote the primes $p>5$ at which the Bernoulli comparison with
$a$ is defined and holds. Put
\[
 U=8/11,\qquad V=2-U=14/11,\qquad
 C_1=400/11,\qquad
 d(x)={\bf1}_{x>4}(4-4U-x/12)_+ .
\]
The weight $d$ here is local to this subsection.
\begin{theorem}\label{th:r14mixed}
For $\max(H(a),H(b))=o(m)$ one has
\begin{equation}\label{eq:r14mixed}
 \frac1m\sum_{p\in C(a,b)}w(p/m)\log p+
 \frac1m\sum_{p\in C_B(a)\setminus C(a,b)}d(p/m)\log p
                 \le C_1+o(1).
\end{equation}
Thus one may replace $C_0$ by $C_1$ in \eqref{eq:r13match}.
\end{theorem}
\begin{proof}
We first allow any fixed $2/3<U<1$, $V=2-U$.
Take $u=\lceil Um\rceil$ and $v=2m-u$ for integral $m$.
The two parity lists, both orders and all endpoint data are as
in Steps 1 and 2 of Theorem~\ref{th:r13match}. There are still
$2m-2$ positive shifts with a successor of the same parity.
Thus the same polynomial degree argument supplies a nonzero
minor missing at most four rows and columns. The new upper
bound in Step 3 is
\[
             \log|\Delta|\le (24U^2+15V^2+o(1))m^2.
\]
Here $u\le v\le2u$, so both integral switches used in
Theorem~12.3\,\cite{P07} are valid. Primes dividing the two
denominators have total logarithmic weight $o(m)$ and may be
omitted throughout at cost $o(m^2)$ in the valuation sum.

\emph{Step 1. Which singleton poles can be used?}
As before set $l=\min(2m,(p-1)/2)$,
$u'=\min(u,\lfloor l/2\rfloor)$ and $v'=l-u'$ for $p>2m$.
The retained lists obey $u'\le v'\le2u'$ for large $m$.
For $p>4m$ take all singular shifts in Step 4 of
Theorem~\ref{th:r13match}. For $2m<p\le4m$ take only
\begin{equation}\label{eq:r14singles}
 \begin{array}{ll}
  s\text{ even},& p/3<s<p-2v,\\
  s\text{ odd}, & p/2<s<p-2u .
 \end{array}
\end{equation}
Write $h_p$ for the number taken. The even interval requires
$p>3v$, and the odd one requires $p>4u$. Either implies $p>2v$
because $v\le2u$. Each even shift taken is below $p/2$ since
$2v\ge 2m\ge p/2$. It belongs to the retained list, since
$s<p-2v\le 2u$ and $s$ is even and below $p/2$.
For a nonempty odd interval $p>4u$ gives $u'=u$, and
$s<p-2u$ implies $s\le 2v'-1$. Also $p\le4m<6u$ implies
$p-2u<2p/3$. Thus the singularity types are precisely those
already evaluated in Step 4.

All shifts in the full list are smaller than $p$ when
\eqref{eq:r14singles} is nonempty. No other pole can collide
with either sign of a chosen shift. Indeed, differences of
positive shifts have absolute value below $p$, same-parity
sums are even and below $2p$, and opposite-parity sums involving
a chosen shift are below $p$ by construction. Also $2s$ is a
unit. This check is needed for the full lists, including the
shifts that were discarded.

\emph{Step 2. Extraction before restoring the missing labels.}
At each chosen shift both the smaller and larger clearing factors
contain exactly one $p$. Omitting units, change the pair
$pP_{s,1},p^2P_{s,2}$ on each side to
\[
                 pP_{s,1},\quad pP_{s,2}-d_0 P_{s,1},
\]
where $d_0=3$ or $2$ at the lower or upper endpoint, respectively.
On the retained block the argument with the nodes $y_t$ in
Steps 4 and 5 of Theorem~\ref{th:r13match} applies verbatim to
any subset of the singular shifts. The polar terms cancel at
each changed node, all coefficients relative to the unscaled
functions are integral, and the error at a joint match lies in
$p\Zp$. Consequently the changed retained block is integral for
all defined comparisons and has rank at most $|S|$ modulo $p$
at a joint match. Reinstating the larger scalings at the unchanged
shifts preserves both statements.

We verify integrality across the boundary of this block.
For a chosen shift $s$ paired with a discarded shift $r$, all
differences between the four signed poles are units, since
$p>2v$ and the isolation check applies. At the pole of $r$,
its own order-$j$ factor $D_r^j$ clears each endpoint
coefficient of order at most $j$. At the poles of $s$ the only
nonintegral part of the endpoint data is the single evaluation
in the table in Step 4 of Theorem~\ref{th:r13match}.
More explicitly, for the partial fractions $\sum\gamma_{i,k}O_{i,k}$
of the changed product, the contribution at $s$ modulo $\Zp$ is
\[
 \sum_k\gamma_{s,k}
 \begin{cases}
 -(3/p)^k & (s\text{ even}),\\
 (2/p)^k & (s\text{ odd}).
 \end{cases}
\]
This is the polar part of that product evaluated at
$s-p/3$ or $p-s-p/2$, respectively. All other terms of the
partial fractions are integral at this argument, by isolation
and integrality of the partial fraction coefficients. The product
itself is integral there by the displayed change and the unit
denominators at $r$. Hence the contribution is integral. This
argument applies with $s$ on either side. The remaining unchanged
entries were integral to begin with.

Undoing each change has elementary divisors $1,p$ up to units,
since the old second function is $p$ times the new second plus
$d_0$ times the first. For a minor of codimension $e\le4$ each
outside factor therefore contributes at least $h_p-e$ powers.
At a joint match the restored block adds at most $2(4m-2l)$ to
the rank of the retained block. Thus the middle factor contributes
at least $(4l-4m-|S|)_+-e$ powers. These estimates add by
Cauchy--Binet, giving
\[
 v_p(\Delta)\ge 2h_p+{\bf1}_{p\in C(a,b)}m w(p/m)-O(1).
\]

\emph{Step 3. A match in just the first coordinate.}
Suppose $p>4m$ and $p\in C_B(a)\setminus C(a,b)$. Compare the
changed matrix with that for an integer lift of $f_p$ in place
of $b$, keeping the original unit row multipliers. The difference
is supported on the two opposite-parity rectangles. Indeed the
simple-pole correction is constant within each parity, and the
sum of the simple-pole coefficients in each product is zero
by its decay at infinity. The pairwise changes preserve the two
parities. The rectangle with even rows has at most $2u$ rows,
and the one with even columns has at most $2u$ columns. The
whole difference thus has rank at most $4u$. The reference
matrix has rank at most $|S|$. This gives a further
$(4m-4u-p/12)_+-O(1)$ powers at these primes, in addition to
$2h_p$. The two kinds of matches used in the theorem are disjoint.

\emph{Step 4. Cost and choice of the lists.}
For $x=p/m$, the count in \eqref{eq:r14singles} gives
\[
 \frac{2h_p}{m}=
 \begin{cases}
 (2x/3-2V)_++(x/2-2U)_++O(1/m),&2<x\le4,\\
 (2U-x/3)_++(2V-x/2)_++O(1/m),&4<x\le48 .
 \end{cases}
\]
Each interval contains half its length up to bounded error,
because its parity is fixed. Integrating the four triangles
by the prime number theorem saves
\[
 \frac{(4-3V)^2}{3}+\frac{(4-4U)^2}{4}
       +\frac{(6U-4)^2}{6}+\frac{(4V-4)^2}{4}.
\]
Subtracting from $24U^2+15V^2$ yields
\[
         22U^2-32U+48=400/11+22(U-8/11)^2 .
\]
Choose $U=8/11$. Division by $m^2$ now gives
\eqref{eq:r14mixed}. Rounding a real $m$ down affects only
boundedly many primes at the jump of $d$, and its other pieces
and $w$ have bounded slopes. The resulting error is $o(1)$.
\end{proof}

\begin{corollary}\label{cor:r14points}
In Corollary~\ref{cor:r13points} the following bounds hold.
The first two numerical columns give the breakpoints in its proof.
\[
\begin{array}{c|cccc}
 q & \alpha/Y_0 & 1/Y_0 & \kappa_q & \tau_q \\ \hline
 1 &1009/3036 &2027/2783 &9072/22297 &756/1331\\
 2 &217/1518 &2602/2783 &1086/14311 &181/1331
\end{array}
\]
In particular the union of simultaneous exception sets of any
two distinct pairs of heights $o(X)$ has lower ordinary density
at least $1086/14311>0.07588$. For fixed pairs its lower relative
logarithmic density is at least $181/1331>0.13598$.
\end{corollary}
\begin{proof}
Discard the second sum of \eqref{eq:r14mixed} and use the same
geometric dual calculation with $C_1$ in place of $C_0$.
In detail, put $r=1/12$, $B=1-r$, $\omega=q C_1/96-1/23$.
Then $\alpha/Y_0=(1-\omega)/2$ and $1/Y_0=(1+\omega)/(2B)$.
The two columns verify
$r<\alpha/Y_0<12/23<1/Y_0<1$, $r/Y_0>1/23$ and
$r\alpha/Y_0<1/23$. Hence the same two successive intervals
contribute to the integral at each geometric scale. Substitution
gives $\kappa_q=(\alpha-r)/B$ and $\tau_q=1-qC_1/A$.
For example, in the second row the ratio of the two
breakpoints is
\[
 \alpha=\frac{217}{1518}\frac{2783}{2602}
        =\frac{2387}{15612}.
\]
Consequently
\[
 \kappa_2=\frac{12\alpha-1}{11}=\frac{1086}{14311},
 \qquad
 \tau_2=1-2\frac{575}{1331}=\frac{181}{1331}.
\]
The crossed-pair identity of Theorem~\ref{th:r13two} gives the
last assertions, using the stronger marginal bounds in the case
of a shared coordinate.
\end{proof}

For a limiting logarithmic table let $z_{ab}$ be a cell mass
and $R_a$ its row mass. Integration over scales as in
Corollary~\ref{cor:r13points} gives
\begin{equation}\label{eq:r14cap}
 z_{ab}+\rho(R_a-z_{ab})\le\gamma_1,\qquad
 \gamma_1=\frac{C_1}{A}=\frac{575}{1331},\qquad
 \rho=\frac{1250/363}{A}=\frac{14375}{351384}.
\end{equation}
Indeed the area of $d$ is
$6(4-4U-1/3)^2=1250/363$, and that of $w$ is $A$.
This also applies on the weighted windows with heights $o(Y)$.
In particular a cell of maximal allowed mass $\gamma_1$ must
carry its entire row.

\subsection{The full exceptional-pair count with the joint constraint}
\label{sec:r14pack}

The new cell bound permits a formula at every threshold. The
two marginal bounds used here are the explicit ones in
Theorem~11.4\,\cite{P07} and Corollary~12.4\,\cite{P07}.
Set
\[
\begin{gathered}
 \beta=1156/2835,\qquad \varphi=71179/200000,\qquad
 \tau_1=1-\gamma_1=756/1331,\\
 h_1=181/2662,\qquad h_2=252/1331 .
\end{gathered}
\]
Thus $h_1=(1-2\gamma_1)/2$ and $h_2=\tau_1/3$.

\begin{theorem}\label{th:r14pack}
Let $0<\lambda<\varphi$ and put
$M=\lceil\varphi/(\varphi-\lambda)\rceil-1$.
The number of fixed rational pairs whose upper relative
logarithmic density of simultaneous exceptions is strictly
less than $\lambda$ is at most
\begin{equation}\label{eq:r14pack}
 N(\lambda)=
 \begin{cases}
  1,&0<\lambda\le h_1,\\
  2,&h_1<\lambda\le h_2,\\
  M+1+{\bf1}_{\{(3M-2)\lambda>M-1\}},
                       &h_2<\lambda<\varphi .
 \end{cases}
\end{equation}
The same bounds hold for ordinary upper density and, with
threshold $\lambda-\varepsilon$ for fixed $\varepsilon>0$,
at every sufficiently large weighted window of
Corollary~\ref{cor:pack10} with heights $o(Y)$.
For example,
\[
\begin{array}{c|rrrrrrrrr}
 \lambda&h_1&h_2&2\varphi/3&3\varphi/4&4\varphi/5&
                0.30&0.32&0.33&0.35\\ \hline
 N(\lambda)&1&2&3&4&5&7&10&15&62
\end{array}
\]
The counts are sharp for abstract sequences satisfying the
two marginal scale inequalities with the stated budgets and
\eqref{eq:r14mixed}. In that comparison class the count is
unbounded for $\lambda\ge\varphi$.
\end{theorem}
\begin{proof}
\emph{Step 1. Reduction to finite tables.}
Select finitely many witnesses. Take limiting masses as in
Corollary~\ref{cor:pack10}, using one residual row and column
and splitting each residual label into three equal conditional
copies. This preserves the selected mismatch probabilities,
enforces the marginal bounds on residual labels and makes every
cell involving a residual label at most $1/3$. Every specified
cell has mass at most $\gamma_1$ by \eqref{eq:r14cap}.
We only need this weaker cell condition for the upper bound.
Partial summation gives the ordinary upper-density assertion.
The slack $\varepsilon$ ensures strict inequalities after taking
a limit in the moving case.

Use $x_a,y_b,t_{ab}$ from Theorem~\ref{th:pack10}. Draw an edge
at $ab$ when $t_{ab}<\lambda$. Every degree is at most $M$
since both mismatch marginals are at least $\varphi$.
For two distinct edges sharing a vertex the sum of their two
mismatches is at least $\varphi$. For disjoint edges it is at
least $1-2\gamma_1$, by the two crossed cells. This gives the
first line. For $\lambda\le h_2$ the row degrees are at most
one and the column degrees at most two since $2h_2<\beta$ and
$3h_2<2\varphi$. Three disjoint edges require $3\lambda>1$.
Thus three edges would require a column of degree two and a
separate edge. Cover by that column and the row of the separate
edge, and put $x=x_a$, $y=y_b$, $t=t_{ab}$ at the intersection.
The disjoint pieces outside the center give
\[
 x-\lambda<t\le y,\qquad
 2(y-\lambda)<t\le x+y-\tau_1 .
\]
Here the last inequality follows from $1-x-y+t\le\gamma_1$.
Substituting $x<y+\lambda$ gives $3\lambda>\tau_1$, impossible.

\emph{Step 2. A mixed cover cannot give $M+2$ edges.}
Now let $h_2<\lambda<\varphi$, so $M\ge2$ and
\[
            (M-1)\varphi/M<\lambda\le M\varphi/(M+1).
\]
If three disjoint edges occur, Step 3 of Theorem~\ref{th:pack10}
gives at most $M$ edges. Indeed this case requires $\lambda>1/3$,
and the bound there is strictly below
$3(3\varphi-1)/(\varphi-\lambda)\le\varphi/(\varphi-\lambda)$.
Otherwise there is a cover by at most two vertices.

For one covering row and one covering column, let $r,s$ count
the edges off their intersection on the row and column,
respectively. If either number is at most one, the total is
at most $M+1$. For $r,s\ge2$ the same disjoint pieces as before
give
\[
 r(x-\lambda)<t,\qquad s(y-\lambda)<t,\qquad
                         t\le x+y-\tau_1 .
\]
If there were at least $M+2$ edges then $r+s\ge M+1$. Adding
the two strict inequalities gives
\begin{align*}
 (M-3)(\varphi-\lambda)
 &\le (r-2)(x-\lambda)+(s-2)(y-\lambda)\\
 &<4\lambda-2\tau_1.
\end{align*}
Rearrangement yields
$(M-3)\varphi+2\tau_1<(M+1)\lambda\le M\varphi$.
This contradicts $2\tau_1>3\varphi$.

\emph{Step 3. Two covering vertices on one side.}
Their two mismatch masses sum to at least one. A degree $j\ge2$
forces the corresponding mass below $j\lambda/(j-1)$.
If both degrees are at least three, $\lambda>1/3$ follows.
Neither degree can then be at least five, since
$(5/4+3/2)\varphi<1$. The total is at most eight, whereas
$\lambda>1/3$ implies $M\ge15$.
Otherwise there are at most $M+2$ edges. Equality requires
degrees $M$ and two, hence
\[
               1<\frac{M\lambda}{M-1}+2\lambda
                 =\frac{3M-2}{M-1}\lambda .
\]
This proves the upper bounds, including their strict endpoints.

\emph{Step 4. Realizing the steps in the comparison class.}
We verify the stronger condition \eqref{eq:r14cap} on every
cell in the examples. In each table the mismatch at a cell is
the total mass off its row and column. One zero mismatch is
obtained by assigning mass $1/4$ to each of
$(0,1),(0,2),(1,0),(2,0)$. For two and three small mismatches,
respectively, use
\[
 \begin{pmatrix}0&\gamma_1\\ \gamma_1&0\\ h_1&h_1\end{pmatrix},
 \qquad
 \begin{pmatrix}\gamma_1&0\\ h_2/2&h_2\\ h_2/2&h_2\end{pmatrix}.
\]
In the first table the first two diagonal mismatches equal
$h_1$. In the second the upper right and last two left
mismatches equal $h_2$. A maximal cell occupies its whole row.
All smaller rows have total mass below $\gamma_1$. Column
masses are bounded by $\max(1/2,\gamma_1+h_2)<1-\varphi$.
The three-edge construction covers $M=2$ and $\lambda>h_2$
since then $\lambda\le 2\varphi/3<1/4$.

For $M\ge3$ put $z=(M-1)\varphi/M<\lambda$.
Use two columns and $M$ rows. The first row and each of the
remaining $M-1$ rows are, respectively,
\[
 (1-\varphi-z,\ \varphi-z),\qquad
            (z/(M-1),\ z/(M-1)).
\]
The columns total $1-\varphi$ and $\varphi$. The first row
has mass $1-2z\le1-4\varphi/3<1-\beta$, and all other rows
have mass $2\varphi/M$. Both first-row mismatches equal $z$.
Every other first-column mismatch equals
$\varphi-z/(M-1)=z$, giving $M+1$ edges. For the first row
the larger left-hand side of \eqref{eq:r14cap} is
\[
        1-\varphi-z+\rho(\varphi-z)
               \le1-5\varphi/3+\rho\varphi/3<\gamma_1 .
\]
All other rows have total mass below $\gamma_1$.

When $(3M-2)\lambda>M-1$, choose a rational $y$ with
\[
  \max(\varphi,1-2\lambda)<y<
           \min(1/2,M\lambda/(M-1)).
\]
The interval is nonempty by the indicator condition,
$\lambda>(M-1)\varphi/M$ and $\lambda>1/4$.
Put mass $y/M$ on each of $M$ rows in column two and
$(1-y)/2$ on two further rows in column one. Each row has
a single nonzero cell below $\gamma_1$, and both column
masses lie in $[\varphi,1-\varphi]$. On the first $M$ rows
the mismatch in column one is $y(1-1/M)<\lambda$. On the
last two rows the mismatch in column two is
$(1-y)/2<\lambda$. Thus $M+2$ is attained.

In all examples take distinct rational labels and repeat a finite
period in prime order. For a fixed cell, partial summation
of the two kernels in \eqref{eq:r14mixed} gives
$A z_{ab}+(1250/363)(R_a-z_{ab})+o(1)$, which is at most
$C_1+o(1)$ by \eqref{eq:r14cap}. A moving comparison with
a different rational label contributes only on prime divisors
of a nonzero cross difference of logarithmic size $o(m)$.
An absent second label simply means $z_{ab}=0$. The marginal
checks are the same as in Proposition~\ref{prop:jointmodels}.
Letting $M$ grow in the $M+1$ construction gives arbitrarily
many mismatches strictly below $\varphi$.
\end{proof}

The first construction in Step 4 can put its zero mismatch at
any prescribed rational pair, including $(0,0)$. This is an
obstruction to deriving a positive bound there from these scale
inequalities alone. It leaves Conjectures~\ref{conj:jointzero},
\ref{conj:jointfixed}, \ref{conj:onefixed} and
\ref{conj:onemoving} open.

\section{Consequences for simultaneous exceptions}\label{sec:fibres16}
We return to Conjectures~\ref{conj:jointzero}--\ref{conj:onemoving}.
Keeping one coordinate fixed at zero strengthens the available
bounds when the other coordinate varies. To use reciprocal weights
on short multiplicative windows we first record a general observation.

\begin{lemma}\label{lem:reciprocal16}
Suppose $P$ is continuous, nonnegative and supported on $[l,u]$
with $0<l<u$ and integral $I>0$. For sets of primes $D_X$
suppose that uniformly for $Y/u\le y\le X/l$,
\[
 \sum_{p\notin D_X} P(p/y)\log p\le (R+o(1))y .
\]
If $Y\to\infty$ and $X/Y\to\infty$, then
\[
 \liminf \frac{\sum_{Y<p\le X,\ p\in D_X}1/p}
                 {\log(\log X/\log Y)}\ge 1-R/I .
\]
This holds even when the denominator tends to zero.
\end{lemma}
\begin{proof}
For $Y\le Z\le X$ integrate from $Y/u$ to $Z/l$ against $dy/y^2$.
Each prime of the complement in $(Y,Z]$ contributes $I(\log p)/p$,
since $p/(Z/l)\le l$ and $p/(Y/u)\ge u$. Positivity and Mertens'
estimate thus give, uniformly in $Z$,
\[
 A(Z):=\sum_{\substack{Y<p\le Z\\p\in D_X}}\frac{\log p}{p}
 \ge (1-R/I-o(1))\log(Z/Y)-O(1).
\]
Abel summation gives the reciprocal sum as
\[
 \frac{A(X)}{\log X}+\int_Y^X\frac{A(t)}{t\log^2t}\,dt .
\]
The coefficient of $1-R/I-o(1)$ here equals
$\log(\log X/\log Y)$, by integration by parts applied to
$\log(t/Y)$. The total error from the bounded terms is
$O(1/\log Y)$. Write $z=\log(X/Y)/\log Y$. If $z\ge1$ the
normalization is at least $\log2$. Otherwise
$\log(1+z)\ge z/2$, and the relative error is at most
$O(1/\log(X/Y))$. Both tend to zero. The same calculation
with all primes gives asymptotic equivalence to the denominator.
\end{proof}

\begin{proposition}[One zero coordinate]\label{prop:fibre16}
Consider $k$ distinct rational targets $a_1,\ldots,a_k$
in the Bernoulli coordinate, with the Fermat coordinate fixed at
zero. For each pair let $m_i$ be the proportion of simultaneous
exceptions. The targets may vary with the endpoints, remaining
distinct at each cutoff, while $k$ is fixed. In the following table
$\liminf\sum_i m_i\ge(k-1)\Delta$. The right column applies
with the Bernoulli target zero and the Fermat coordinate varying.
\[
\begin{array}{l|cc}
 \text{measure and range}&\Delta\ (a_i,0)&\Delta\ (0,a_i)\\ \hline
 \text{count up to }X&0.33676769703891438&0.29463231208360215\\
 \text{count on }(X/3,X]&0.17496809389848859&0.04149494751\\
 (\log p)/p\text{ or }1/p\text{ on }(Y,X]&0.4745826489378635&0.4185982828
\end{array}
\]
Normalize by the total prime mass in the indicated range. Assume
$\max_iH(a_i)=o(X)$ for the first two rows and $o(Y)$ for the
last row, where $Y\to\infty$ and $X/Y\to\infty$. In particular,
among fixed pairs $(a,0)$ at most two can have upper reciprocal
density of simultaneous exceptions strictly below $0.30$.
For pairs $(0,a)$ the corresponding bound is three.
\end{proposition}
\begin{proof}
Write $a_i=u_i/v_i$ in lowest terms. Omit the prime divisors of
the nonzero integer
\[
 M=\prod_i v_i\prod_{i<j}(u_i v_j-u_j v_i).
\]
We have $\log|M|=O_k(\max_i H(a_i))$. In the counting ranges
the primes at most $\sqrt X$ have density zero. Each larger
prime dividing $M$ costs at least $(\log X)/2$ in this budget.
On the weighted window the discarded $(\log p)/p$ mass is at most
$\log|M|/Y=o(1)$ and the reciprocal mass is
$o(1/\log Y)$. The last comparison in Lemma~\ref{lem:reciprocal16}
shows that these losses are negligible after normalization.
At every remaining prime where the fixed comparison fails,
at most one variable target can agree. Summing this pointwise
inequality proves the assertion by Theorems~16.1\,\cite{P07},
17.1\,\cite{P07}, 13.1\,\cite{P07},
Corollary~13.3\,\cite{P07} and Lemma~\ref{lem:reciprocal16}.
Here the zero targets are fixed, so uniformity over scales follows
directly from the single-scale inequalities.
For full reciprocal density take $Y=\log X$, which removes
$o(\log\log X)$ mass. If all $k$ upper densities are less than
$\lambda<\Delta$, then $(k-1)\Delta<k\lambda$ and
$k<\Delta/(\Delta-\lambda)$. Substitution yields the stated bounds.
\end{proof}

\begin{proposition}[A limitation of the strengthened inequalities]
\label{prop:model16}
There exist abstract pairs of residues satisfying the Bernoulli
inequalities (13.1)\,\cite{P07} for all fixed $h$ and every target
of height $o(X)$, the five corrected Fermat inequalities for
target zero and the joint estimate \eqref{eq:r14mixed} for every
pair of height $o(X)$ at the corresponding scale, but having
no simultaneous exception at $(0,0)$. For each coordinate the
zero comparison has exception density exactly one half.
\end{proposition}
\begin{proof}
Assign primes above five cyclically in increasing order to the six
pairs
\[
 (0,1),\ (1,0),\ (0,2),\ (2,0),\ (0,3),\ (3,0).
\]
Each colour has weighted mass one sixth for every fixed
piecewise Lipschitz profile on a compact positive scale. Indeed
its counting function differs from one sixth of the prime count
by $O(1)$. Partial summation with $P(t/y)\log t$ incurs an error
$O_P(\log y)$ before division by $y$. The prime number theorem
gives the limiting normalized mass $\int P/6$.
For a moving target $a=u/v$, an equality to a colour $j$ other
than an exact rational identity requires $p\mid u-jv$. Such
primes and denominator primes have total logarithmic mass
$O(H(a))=o(y)$ at scale $y$. The same argument applies to both
coordinates.

Each row and column thus occupies at most half the mass.
For Bernoulli kernels $1-R_h/I_h\le q_*<1/2$ by
\cite[Lemma~5]{OgarkoW}. For the five Fermat profiles direct
trapezoidal integration at their knots gives
$\int P_d/2<R_d^\circ$, as checked in \texttt{periodic.py}.
Finally every cell has mass at most $1/6$. Even charging the
whole row in the second term of \eqref{eq:r14mixed} gives
\[
 \frac{1936}{6\cdot23}+\frac{1250}{2\cdot363}
 <\frac{400}{11}.
\]
This proves all the claimed inequalities. Every pair has one
zero coordinate, and exactly three colours have each specified
zero. The assertions follow. The model also violates uniform
density one, since $H(0)=\log3$.
\end{proof}

This is a counterexample to deduction from the listed inequalities
alone. It uses assigned colours in place of the actual Bernoulli
and Fermat residues. All four arithmetic conjectures remain open here.

\section{Polynomial certificates for the agreement mass}\label{sec:Vjoint19}
\subsection{A simultaneous polynomial criterion for all four conjectures}

The following finite result works for arbitrary residue arrays.
It includes the event that either comparison agrees, the event
that both agree and any prescribed threshold for the number of
agreements. Auxiliary polynomials for agreement modulo many primes
already occur in Goldreich, Ron and Sudan~\cite{GRSV17}.
Here we need bounds in both directions, with one polynomial that
is nonzero on a whole set of rational targets.

Let $\mathcal P$ be a nonempty finite set of primes,
$S=\sum_{p\in\mathcal P}\log p$, and $r\ge1$. For each $p$ prescribe
$\xi_{p,i}\in\mathbb F_p$ for $1\le i\le r$ and a family
$\mathcal A_p$ of subsets of $\{1,\ldots,r\}$. For
$\mathbf c=(h_i/k_i)_i\in\mathbb Q^r$ in reduced coordinates,
$k_i>0$, put
\[
 I_p(\mathbf c)=\{i:k_i\xi_{p,i}=h_i\text{ in }\mathbb F_p\},
 \qquad
 W(\mathbf c)=\sum_{\substack{p\in\mathcal P\\
              \exists A\in\mathcal A_p,\ A\subseteq I_p(\mathbf c)}}\log p .
\]
A denominator prime cannot create an agreement because $h_i$
and $k_i$ are coprime. With $\mathcal A_p=\{\{1\},\{2\}\}$
we count the union of the two agreement sets, charging each prime
only once.

For a nonempty finite set $\mathcal C\subset\mathbb Q^r$ and integers
$d_i\ge1$, consider integral polynomials $P(T_1,\ldots,T_r)$ with
degree at most $d_i$ in $T_i$ and the following two properties.
\begin{enumerate}
\item For each $p\in\mathcal P$ and $A\in\mathcal A_p$, substituting
$T_i=\xi_{p,i}$ for $i\in A$ gives the zero polynomial in the
remaining variables over $\mathbb F_p$.
\item $P(\mathbf c)\ne0$ for all $\mathbf c\in\mathcal C$.
\end{enumerate}
The constant $\prod_{p\in\mathcal P}p$ is admissible. Let $L$
be the minimum of $\log\|P\|_\infty$, using the largest absolute
coefficient. Write
\[
 H_i=\max_{\mathbf c\in\mathcal C} H(c_i),\quad
 W_*=\max_{\mathbf c\in\mathcal C} W(\mathbf c),\qquad
 n=\prod_i(d_i+1).
\]

\begin{theorem}\label{th:Vpoly17}
With this notation,
\begin{align*}
 W_*-\sum_i d_i H_i-\log n\ \le\ L\ \le\
 W_*+\sum_i\left(\frac{S}{d_i+1}+d_i\log 2\right)
                       +\log n+\log|\mathcal C| .
\end{align*}
\end{theorem}

\begin{proof}
\emph{Step 1. Evaluate after clearing denominators.}
For any admissible polynomial the integer
$N=P(\mathbf c)\prod_i k_i^{d_i}$ is nonzero. If $A\subseteq
I_p(\mathbf c)$ witnesses a counted prime then $k_i$ is invertible
for $i\in A$. Substitute these coordinates first, obtaining zero
coefficientwise modulo $p$. Multiplying the remaining monomials
by their respective denominators to the full degrees preserves
that zero even if $p$ divides some remaining denominator. Thus
$p\mid N$. Distinct primes multiply and
\[
 e^{W(\mathbf c)}\le |N|
   \le n\|P\|_\infty\prod_i\max(|h_i|,k_i)^{d_i}.
\]
Taking logarithms and maximizing gives the lower bound.

\emph{Step 2. A polynomial in each variable.}
Set $M_i=\lfloor e^{S/(d_i+1)}\rfloor$. The $(M_i+1)^{d_i+1}$
coefficient lists with entries between $0$ and $M_i$ outnumber
the $e^S$ possible lists of evaluations at $\xi_{p,i}$ modulo the
respective primes. Subtracting two with the same evaluations gives
a nonzero $P_i\in\Z[T_i]$ of degree at most $d_i$ with
$\log\|P_i\|_\infty\le S/(d_i+1)$ and
$P_i(\xi_{p,i})=0$ modulo every $p\in\mathcal P$.

\emph{Step 3. Remove precisely the rational factors at a given target.}
Fix $\mathbf c\in\mathcal C$ temporarily. Write
\[
 P_i=(k_iT_i-h_i)^{e_i}Q_i,\qquad Q_i(c_i)\ne0.
\]
The quotient is integral by Gauss's lemma since the linear factor
is primitive. We claim
$\|Q_i\|_\infty\le2^{d_i}\|P_i\|_\infty$.
For $e_i=0$ this is immediate. Otherwise reverse the coefficient
lists using their actual degrees, turning the factor into
$(k_i-h_it)^{e_i}$, where $t$ is the reversed variable.
If $k_i\ge |h_i|$, the coefficients through degree $d_i-e_i$ of
its reciprocal have absolute sum at most
\[
 k_i^{-e_i}\sum_{j=0}^{d_i-e_i}
    \binom{e_i+j-1}{j}(|h_i|/k_i)^j
 \le \binom{d_i}{e_i}\le2^{d_i}.
\]
The first inequality follows by summing Pascal's identity.
Multiplication by the reversed $P_i$ proves the claim.
If $k_i<|h_i|$, apply the identical expansion to
$(-h_i+k_it)^{-e_i}$ without reversing the lists. This argument
also covers a zero target by the first case.

\emph{Step 4. Recover all required congruences at the cost of one
copy of each counted prime.}
Form the integral polynomial
\[
 P_{\mathbf c}=e^{W(\mathbf c)}\prod_i Q_i(T_i).
\]
Here the scalar is exactly a product of distinct primes.
At an uncounted prime, each $A\in\mathcal A_p$ contains an
$i\notin I_p(\mathbf c)$. The removed factor is a unit at
$\xi_{p,i}$, so $Q_i(\xi_{p,i})=0$ modulo $p$ by Step 2.
This proves the first property for every prime. At $\mathbf c$
the value is nonzero. Since the variables are separate, the
coefficient bound is
\[
 \log\|P_{\mathbf c}\|_\infty
 \le W_*+\sum_i\big(S/(d_i+1)+d_i\log2\big).
\]

\emph{Step 5. Make the nonvanishing simultaneous.}
Choose from these polynomials a basis $B_1,\ldots,B_s$ of their
rational span. There are at most $n$ basis elements. Put
$K=|\mathcal C|$. In the grid $\{0,\ldots,K\}^s$, the equation
$\sum_j u_j B_j(\mathbf c)=0$ excludes at most $(K+1)^{s-1}$
vectors for any one $\mathbf c$. Indeed some basis value is
nonzero because $P_{\mathbf c}(\mathbf c)\ne0$, and fixing the
other entries determines that coefficient uniquely. The union
excludes at most $K(K+1)^{s-1}<(K+1)^s$ vectors. For a surviving
choice, $\sum_j u_j B_j$ retains the congruences and is nonzero
at every target. Its norm is at most $nK$ times the bound in
Step 4. This proves the upper bound.
\end{proof}

\begin{corollary}\label{cor:Vpoly17}
Take $\mathcal P=\{5<p\le X\}$, fixed $r$ and any nonempty
target sets with $H=\max_iH_i=o(X)$. Use the same degree
$d=\lfloor\sqrt{S/H}\rfloor$ in every variable for large $X$.
Then, uniformly in the arrays and the prescribed families,
\[
       \frac L S=\frac{W_*}{S}+O_r\big(\sqrt{H/S}\big).
\]
For $r=1$ use $\mathcal A_p=\{\{1\}\}$ and either arithmetic
sequence. Conjecture~\ref{conj:onefixed} is equivalent to
$L=o(S)$ for every singleton, and Conjecture~\ref{conj:onemoving}
to $L=o(S)$ for every height ball in its statement.
For $r=2$ take $(\xi_{p,1},\xi_{p,2})=(b_p,f_p)$ and
$\mathcal A_p=\{\{1\},\{2\}\}$. Conjecture~\ref{conj:jointzero}
is equivalent to $\limsup L/S<1$ for $\mathcal C=\{(0,0)\}$.
Conjecture~\ref{conj:jointfixed} is equivalent to the same strict
inequality for each fixed singleton pair.
\end{corollary}
\begin{proof}
Each coordinate has at most $(2e^H+1)e^H$ choices, so
$\log|\mathcal C|=O_r(H)$. By the prime number theorem $S\sim X$.
Now $dH\le\sqrt{SH}$, $S/(d+1)\le\sqrt{SH}$ and $H\ge\log 3$.
Theorem~\ref{th:Vpoly17} gives the estimate.
For every subset $\mathcal U$ of the primes in the range,
\[
 0\le \#\mathcal U\log X-\sum_{p\in\mathcal U}\log p
      \le \pi(X)\log X-S=o(X).
\]
Thus the two normalized masses differ by $o(1)$ uniformly.
Denominator primes have total logarithmic mass at most $rH=o(S)$.
Up to those primes and the primes at most five, the complement
of the counted event is exactly the required disagreement event.
Maximizing over a ball corresponds to minimizing the disagreement
proportion. These observations give all four equivalences.
\end{proof}

\subsection{Uniformity outside a short list}
For each of the two arithmetic sequences separately take the
single polynomial of Step 2 with
$d=\lfloor\sqrt{S/H_0}\rfloor$, where $\log3\le H_0=o(X)$ is a
chosen height ceiling. Exclude its at most $d$ distinct rational
roots. For every remaining $c$ of height at most $H_0$, Step 1
applied to this polynomial gives
\[
 \sum_{\substack{5<p\le X\\ \xi_p=c\bmod p}}\log p
 \le \frac{S}{d+1}+dH_0+\log(d+1)
 \le 2\sqrt{SH_0}+\log(d+1).
\]
Consequently the defined disagreement proportion tends to one
uniformly outside the list. For pairs, remove the vertical and
horizontal lines through the corresponding two lists. Outside
these lines the simultaneous disagreement proportion tends to
one uniformly by the union bound.

In fact let a probability distribution on target pairs in the box
have largest marginal point mass $\delta_X$, the maximum mass of
any vertical or horizontal line. Assume only $\delta_X\to0$.
Repeat the construction with degree
\[
 D_X=\left\lfloor\min\{\sqrt{S/H_0},\delta_X^{-1/2}\}\right\rfloor .
\]
The removed lines have combined probability at most
$2D_X\delta_X\le2\sqrt{\delta_X}$. Away from those lines, the
combined agreement mass divided by $S$ is at most
\[
 \frac{2}{D_X+1}+\frac{2D_XH_0}{S}
                 +\frac{2\log(D_X+1)}{S}
 =O\big(\sqrt{H_0/S}+\sqrt{\delta_X}\big).
\]
The denominator primes cost at most $2H_0/S$ more. Passing to
counts as above shows that the expected simultaneous disagreement
proportion tends to one for every such distribution, with arbitrary
dependence between its coordinates.

The lists depend on $X$. A prescribed target, especially zero,
could remain on them. Step 4 of the theorem itself uses the
unknown agreement primes. It gives the converse for the
criterion, but gives no independent upper bound on their mass.
The four conjectures therefore remain open in this paper.

\section{How many agreements can a height budget force?}
\label{sec:Vheight18}

The short list in Corollary~\ref{cor:Vpoly17} leaves a question
about the rate in Conjecture~\ref{conj:onemoving}. How small can
the worst agreement mass become after deleting an arbitrary list?
We first give a lower bound for the two arithmetic sequences. We
then determine the sharp universal bounds at linear height, where
the treatment of denominator primes makes a difference.

Throughout this section $X\ge7$ is an integer, $L=\log X$,
$\mathcal P$ is any subset of the primes in $(5,X]$, and
$S=\sum_{p\in\mathcal P}\log p$. Write $w(T)=\sum_{p\in T}\log p$.
For residues $\xi_p$ put
\[
 A(c)=\{p\in\mathcal P:k\xi_p=h\bmod p\},\qquad
 m(c)=w(A(c)),\qquad h_0(c)=\log\max(|h|,k)
\]
when $c=h/k$ is reduced, $k>0$. Thus
$h_0(c)\le H(c)\le h_0(c)+\log4$. A prime dividing $k$ does
not belong to $A(c)$. We use the congruence lattice familiar
from rational reconstruction, as in B\"ohm, Decker, Fieker
and Pfister~\cite{BDFP18}. The choice of the set of congruences
will depend on a shortest vector for an initial set.

\subsection{Escaping a prescribed finite list}

\begin{lemma}\label{lem:Vescape18}
Let $T\subseteq\mathcal P$ and $N=\prod_{p\in T}p$. Define
\[
 \Lambda_T=\{(x,y)\in\Z^2:x\equiv \xi_p y\bmod p\ (p\in T)\}.
\]
Let $\lambda_T$ be the logarithm of the least nonzero maximum
norm in $\Lambda_T$. Suppose $u\ge0$ and
\[
       w(T)\le 2u,\qquad w(T)-\lambda_T\le u+L+\log2.
\]
Given any list of $K$ rational numbers there is a rational
$c$ outside the list satisfying
\[
 H(c)\le u+4L+\tfrac12\log(K+1),\qquad
 w(T\cap A(c))\ge w(T)-15L .
\]
\end{lemma}

\begin{proof}
\emph{Step 1. Two short independent vectors.}
The Chinese remainder theorem gives a basis $(N,0),(a,1)$,
where $a$ has the prescribed residues. A shortest nonzero
vector $v$ has norm at most $\sqrt N$. Indeed the
$(\lfloor\sqrt N\rfloor+1)^2>N$ points with both coordinates
between zero and $\lfloor\sqrt N\rfloor$ cannot have distinct
values of $x-ay\bmod N$. Their difference gives the bound.
The coefficients of $v$ in the basis have greatest common divisor
one, since otherwise division by that divisor shortens $v$.
B\'ezout's identity therefore extends $v$ to a basis $v,z$.

Let $V=\|v\|_\infty$. Subtract a multiple of $v$ from $z$ so
that its coordinate at a position with $|v_i|=V$ has absolute
value at most $V/2$. Expanding the determinant of absolute value
$N$ bounds the other coordinate by $N/V+V/2$. Thus
\[
 V\le e^u,\qquad \|z\|_\infty\le 3N/(2V)\le3Xe^u .
\]
The last two inequalities use $V^2\le N$ and
$\log(N/V)=w(T)-\lambda_T$.

\emph{Step 2. Many distinct directions.}
Put $M=X\lceil\sqrt{K+1}\rceil$. Among $1\le i,j\le M$ retain
the coprime pairs. Fewer than $3M^2/4$ pairs are discarded,
since
\[
 \sum_{d=2}^\infty\lfloor M/d\rfloor^2
 \le M^2\sum_{d=2}^\infty d^{-2}
 < M^2\left(\frac14+\int_2^\infty t^{-2}\,dt\right).
\]
Distinct retained pairs give distinct directions $iv+jz$ by
linear independence. Remove the at most $K+1$ directions in the
list or with zero second coordinate. Since $M^2\ge49(K+1)$,
more than $M^2/5$ remain. For each direction reduce the ratio
of its coordinates to $c$. We have
\[
 H(c)\le \log(4M(V+\|z\|_\infty))
 \le u+2L+\log32+\tfrac12\log(K+1).
\]
Here $\log32\le 2L$.

\emph{Step 3. Loss on reducing a ratio.}
For $p\in T$ reduction of the basis matrix modulo $p$ has
rank one. Its determinant is divisible by $p$ but not by $p^2$.
The condition $iv+jz=0\bmod p$ is therefore one nontrivial
linear equation, satisfied by at most $M^2/p+M$ grid points
by fixing one coordinate and counting the other. Otherwise
the second coordinate is a unit, since the first equals
$\xi_p$ times the second modulo $p$. Such a prime is retained
in $A(c)$.

The total lost weight divided by the number of remaining
directions is consequently at most
\[
 5\sum_{p\in T}\frac{\log p}{p}+\frac{5w(T)}M\le15L.
\]
Indeed $w(T)\le XL$ and
\[
 X\sum_{p\in T}\frac{\log p}{p}
 \le\sum_{p\in T}\lfloor X/p\rfloor\log p+w(T)
 \le\log(X!)+w(T)\le2XL.
\]
At least one direction incurs no more than this average.
\end{proof}

\begin{theorem}\label{th:Vbalance18}
Let $0\le t\le\min(2u,S)$. For any list of $K$ rational numbers
at least one of the following holds.
\begin{enumerate}
\item There is a rational $c$ outside the list with
$H(c)\le u+4L+\tfrac12\log(K+1)$ and $m(c)\ge t-17L$.
\item There is a rational $c_*$ with $h_0(c_*)\le u$ such that
\[
         S-m(c_*)<t-u-h_0(c_*).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1. Initial congruences.}
From a set of weight at least $a\ge0$ one can choose a subset
with weight in $[a-L,a]$ by stopping just before a partial
sum would exceed $a$. Use this with $a=t$ to obtain $T$.
If $\lambda_T\ge t-u-L-\log2$, Lemma~\ref{lem:Vescape18}
immediately gives the first conclusion.

\emph{Step 2. Interpret a shorter vector.}
Otherwise take a shortest vector $v$. Its second coordinate is
nonzero, as a nonzero vector with second coordinate zero has
logarithmic norm at least $w(T)\ge t-L$. Write
$v=q(h,k)$ with $q$ a nonzero integer and $c_*=h/k$ reduced.
Put $b=h_0(c_*)$, so $b\le\lambda_T<u$ and
$\log|q|=\lambda_T-b$. A prime in $T$ not dividing $q$ must
belong to $A(c_*)$. Hence
\[
 m(c_*)\ge w(T)-\log|q|
        \ge t-L-\lambda_T+b>u+b+\log2.
\]
If the second conclusion holds we are done. Otherwise the
complement of $A(c_*)$ has weight at least $t-u-b$, which
is positive because $b\le\lambda_T<t-u-L-\log2$.

\emph{Step 3. Rebalance the congruences.}
Choose $T_1\subseteq A(c_*)$ and
$T_2\subseteq\mathcal P\setminus A(c_*)$ with
\[
 u+b-L\le w(T_1)\le u+b,\qquad
 t-u-b-L\le w(T_2)\le t-u-b .
\]
Then $T'=T_1\cup T_2$ has weight between $t-2L$ and $t$.
For any nonzero $(x,y)\in\Lambda_{T'}$ put
$\ell=\log\max(|x|,|y|)$. If $kx-hy=0$, primitivity gives
$(x,y)=j(h,k)$ with $j\in\Z$. Every prime in $T_2$ divides
$j$, so $\ell\ge b+w(T_2)\ge t-u-L$. If $kx-hy\ne0$, each
prime in $T_1$ divides this nonzero integer and
\[
 e^{w(T_1)}\le |kx-hy|\le2e^{b+\ell}.
\]
Consequently $\ell\ge u-L-\log2\ge t-u-L-\log2$.
In both cases $\lambda_{T'}\ge t-u-L-\log2$. Applying
Lemma~\ref{lem:Vescape18} to $T'$ proves the first conclusion.
\end{proof}

\begin{corollary}\label{cor:Vmany18}
For either $\xi_p=b_p$ or $\xi_p=f_p$ take all primes $5<p\le X$.
Let $B=o(X)$, $B\ge\log3$. Suppose $B\ge4L+\tfrac12\log(K+1)$.
For all sufficiently large $X$, after excluding any $K$ rationals,
there remains a target $c$ with $H(c)\le B$ and
\[
          m(c)\ \ge\ 2B-\log(K+1)-25L .
\]
In particular, if $B/L\to\infty$, for every fixed $0<\varepsilon<2$
there are more than $\lfloor e^{\varepsilon B/2}\rfloor$
distinct targets of height at most $B$ each giving at least
$(2-\varepsilon)B/\log X$ defined agreements.
\end{corollary}
\begin{proof}
Put $u=B-4L-\tfrac12\log(K+1)$ and $t=2u$. Here $2u\le S$
eventually. In the second alternative of Theorem~\ref{th:Vbalance18}
we would have $H(c_*)\le B+\log4=o(X)$ and
$S-m(c_*)<u=o(X)$. This contradicts
Theorem~16.1\,\cite{P07} for $b_p$ or
Corollary~12.4\,\cite{P07} for $f_p$. Indeed, each gives
a positive lower proportion of defined disagreements and the
uniform conversion of counts to weights in
Corollary~\ref{cor:Vpoly17} applies. The first alternative gives
the displayed bound. For the last assertion let
$K=\lfloor e^{\varepsilon B/2}\rfloor$. Then
$\log(K+1)+25L\le\varepsilon B$ eventually. If at most $K$
targets qualified, exclude all of them and extend the list to
size $K$. The first assertion supplies another, since every
prime contributes at most $\log X$.
\end{proof}

This gives a lower bound on the largest possible agreement mass.
It is compatible with Conjecture~\ref{conj:onemoving}, whose
normalization is of order $X$. In particular, a proposed upper
bound $o(B)$ for agreement mass after deleting a list with
$\log(K+1)=o(B)$ would fail when $\log X=o(B)$.

\subsection{Two sharp universal height laws}

Take $\mathcal P$ to be all primes in $(5,X]$. Let
$D_X(B)=\max_{H(c)\le B}m(c)$. For $r$ residue coordinates define
$U_X(B_1,\ldots,B_r)$ to be the largest weight of primes at which
at least one coordinate agrees or is undefined, with
$H(c_i)\le B_i$. All budgets are at least $\log3$. For $r=1$
this is the weighted complement used in
Conjecture~\ref{conj:onemoving}, and for $r=2$ it corresponds
to the complement of $J_X$.

\begin{theorem}\label{th:Vminimax18}
For every residue array,
\begin{align}
 D_X(B)&\ge \min\{2B,(S+B)/2,S\}-25L,\label{eq:Vdef18}\\
 U_X(B_1,\ldots,B_r)&\ge
                   \min\{2\textstyle\sum_i B_i,S\}-8rL.
 \label{eq:Vundef18}
\end{align}
If $B/S\to\delta\ge0$ or $B_i/S\to\delta_i\ge0$ with $r$
fixed, the limits of the respective infima over all arrays
after division by $S$ are
\[
 \min\{2\delta,(1+\delta)/2,1\},\qquad
 \min\{2\textstyle\sum_i\delta_i,1\}.
\]
The same limits hold for proportions by prime count.
\end{theorem}

\begin{proof}
\emph{Step 1. Defined agreements.}
If $B<4L$ the first lower bound is trivial. Otherwise take
$u=B-4L$ and $t=\min\{2u,(S+u)/2,S\}$. Apply
Theorem~\ref{th:Vbalance18} with the empty list. Its second
alternative gives $H(c_*)\le u+\log4\le B$ and
$m(c_*)>S-t+u\ge t$, which suffices as well. Replacing
$u$ by $B$ increases the minimum by at most $8L$.

\emph{Step 2. Cover a prescribed set when undefined values count.}
Given a nonempty $T$, order its primes increasingly. Put the
largest possible final segment of weight at most $w(T)/2$ in $A$
and the rest in $C$. Thus $w(C)\le w(T)/2+L$ and
$|C|\ge |A|$, since the primes in $A$ are larger and
$w(A)\le w(C)$. Put $k=\prod_{p\in A}p$, $N=\prod_{p\in C}p$,
and choose $0\le h_0<N$ with $h_0\equiv k\xi_p\bmod p$ on $C$.
Choose $h=h_0+jN$ with $0\le j<4X$. For each $p\in A$ at most
$4X/p+1$ choices give $p\mid h$. If $A$ is nonempty, its smallest
prime is at least $2|C|+7$ because the primes in $C$ are distinct
odd integers at least seven. Thus $\sum_{p\in A}1/p<1/2$.
Fewer than $2X+|A|<4X$ choices are lost, so a coprime choice
exists. It gives a defined agreement on $C$ and an undefined
comparison on $A$. Moreover
\[
 H(h/k)\le \log(2+4XN+k)
       \le w(T)/2+L+\log(4X+3)\le w(T)/2+3L .
\]
The empty set can be covered by $c=0$.

Give coordinate $i$ capacity $a_i=(2B_i-6L)_+$. Take successively
from the remaining primes a set of weight at most $a_i$ and
within $L$ of the lesser of $a_i$ and the remaining weight.
When $a_i=0$ use the empty set. If all primes are used the
claim follows. Otherwise each step takes weight at least
$a_i-L$, since a remaining set of weight at most $a_i$ could
be taken in full. Step 2 covers these disjoint sets with the
respective budgets. The loss is at most $7rL$, which implies
\eqref{eq:Vundef18}.

\emph{Step 3. Counting arrays for the upper bound.}
Let $n=|\mathcal P|$. Choose the residues independently and
uniformly in their respective fields, independently also between
coordinates. Fix a subset $T$ and assign each of its primes to
one coordinate required to agree or be undefined. Write $T_i$
for the assigned subsets. For given denominators $k_i$ and
reduced targets, the probability that all requirements hold is
\[
 e^{-w(T)}\prod_{i=1}^r\prod_{\substack{p\in T_i\\p\mid k_i}}p .
\]
Indeed only primes not dividing the relevant denominator cost a
factor $1/p$. To sum over denominators, expand
\begin{align*}
 \sum_{1\le k\le e^{B_i}}\prod_{\substack{p\in T_i\\p\mid k}}p
 &=\sum_{A\subseteq T_i}\left(\prod_{p\in A}(p-1)\right)
    \left\lfloor\frac{e^{B_i}}{\prod_{p\in A}p}\right\rfloor\\
 &\le e^{B_i}\prod_{p\in T_i}\left(1+\frac{p-1}{p}\right)
 \le e^{B_i}2^{|T_i|}.
\end{align*}
For each denominator there are at most $3e^{B_i}$ possible
numerators. Summing these upper bounds for $w(T)\ge t$ gives
\[
 \Pr(U_X\ge t)\le
   3^r\exp\big(2\textstyle\sum_i B_i-t\big)(1+2r)^n .
\]
To see the combinatorial factor explicitly, a subset of size
$j$ has $r^j$ assignments and contributes a factor $2^j$ from
the denominator sums. Summing over the subsets gives
$\sum_{j=0}^n\binom nj(2r)^j=(1+2r)^n$.
The last factor counts one option for an unused prime and
weight two for each of $r$ assignments. Taking
$t=2\sum_i B_i+r\log3+n\log(1+2r)+1$ makes the probability
less than one. Since $n=o(S)$, this establishes the required
upper bound for the infimum for $U_X$, also using $U_X\le S$.
Taking $r=1$ and $D_X\le U_X$ gives the $2\delta$ bound for
the other infimum.

\emph{Step 4. A concentrated array for defined agreements.}
When $B\le S$ choose a subset $A$ of weight within $L$ below
$(S+B)/2$. Give it residue zero and the remaining primes
residue one. The target zero has agreement weight $w(A)$.
For any other reduced target $h/k$, agreement on $A$ requires
$p\mid h$, so the weight there is at most $\log|h|\le B$.
Even with agreement everywhere else the total is at most
\[
               B+S-w(A)\le(S+B)/2+L .
\]
Together with $D_X\le S$ this gives the other upper bounds.
Finally the count-to-weight estimate in
Corollary~\ref{cor:Vpoly17} holds for every subset and hence
survives taking maxima and infima. This proves both limits.
\end{proof}

For example, if both height budgets are asymptotic to $X/4$,
there are pairs for which the proportion of simultaneous defined
disagreements tends to zero, whatever the two residue sequences.
This uses undefined comparisons as part of the complement.
The two sharpness constructions are for general arrays and do
not assert that either extremum occurs for arithmetic residues.

\subsection{A separation even for arbitrarily slow height growth}

\begin{proposition}\label{prop:Vslow18}
Let $g(X)\to\infty$ with $g(X)=o(X)$. There exist abstract
residue pairs for which every fixed rational comparison in
either coordinate is defined and disagrees at all sufficiently
large primes, yet on a sequence of cutoffs there are targets
of height at most $g(X)$ with agreement proportion tending to
$1/2$ in each coordinate and with simultaneous disagreement
proportion tending to zero. The same arrays satisfy all the
inequalities listed in Proposition~\ref{prop:model16}.
\end{proposition}
\begin{proof}
Choose integer cutoffs $Y_j$ recursively so that $Y_1>100$,
$Y_{j+1}>Y_j^2$, and $g(X)\ge H(10j)$ for every $X\ge Y_j$.
On $Y_j<p\le Y_{j+1}$ cycle through the six pairs of
Proposition~\ref{prop:model16}, adding $10j$ to both coordinates.
Initial primes may be assigned arbitrarily.
For a fixed $h/k$ and $i=0,1,2,3$, the integer $h-k(10j+i)$
is eventually nonzero and smaller in absolute value than $Y_j$.
Thus no prime of that block gives a match. Denominator primes
are eventually absent as well.

At $X=Y_{j+1}$ choose both targets equal to $10j$. In the last
block each coordinate matches on half the primes up to a bounded
counting error, and one coordinate always matches. The earlier
primes have proportion tending to zero by the prime number theorem.

It remains to check that moving targets in the scale inequalities
cause no extra contribution. Fix a compact interval
$[l,u]\subset(0,\infty)$ containing the relevant kernel supports.
For large $y$, $[ly,uy]$ meets at most two successive blocks,
since $Y_{j+1}/Y_j\to\infty$. In either block $j=O(\log y)$.
For a comparison of height $o(y)$, primes giving a nonidentical
match divide one of the nonzero integers $h-k(10j+i)$.
Their total logarithmic weight is
$O(H(h/k)+\log(j+1))=o(y)$ since the number of labels is bounded.
The same estimate covers denominator primes. For identical
labels the discrepancy of the count of a given colour from a
sixth of the prime count on any subinterval of one block is
bounded. Partial summation against the piecewise Lipschitz
kernels times $\log p$ costs $O(\log y)$ per block, as in
Proposition~\ref{prop:model16}. Each coordinate therefore has at
most half the weighted mass and each cell at most one sixth,
up to $o(y)$ errors before normalization. The numerical inequalities
in that proposition apply unchanged.
\end{proof}

This separation concerns logical implications between assertions
about residue arrays. It supplies no counterexample for the actual
Bernoulli residues or Fermat quotients. Luo's recent estimate
for rational linear forms in $1,B_{p-3}/3,B_{p-5}/5$
\cite{Luo18} concerns a different event. Even at the zero pair
the required nonvanishing is that of the product
$B_{p-3}q_p(2)$ on a set of positive lower relative density.
None of Conjectures~\ref{conj:jointzero}--\ref{conj:onemoving}
is settled by the present bounds.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P12} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{V_Prime_Densities_EN}.
Selected files in that directory are
\path{checks14/prime_check.py},
\path{additional_checks/mixed_check.py},
\path{checks/packing.py}.
Additional entry points are \path{Verification/R18/V_height18.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The file \texttt{prime\_check.py} checks the isolated-pole changes
on both sides, including entries crossing from the retained to
the discarded lists. It tests the ranks at joint and Bernoulli-only
matches, the dual constants and the three probability constraints
in the examples of Theorem~\ref{th:r14pack}. The finite checks
supplement the proofs.

The file \texttt{mixed\_check.py} imports the interpolation
routines of \texttt{interpolate\_audit.py} and checks the two
cubic sums, the unscaled shifted identities, both types of
singular node, the restored ranks, the geometric weights and
the finite tables in Theorem~\ref{th:r13packing}.

The file \texttt{V\_height18.py} in \texttt{Verification/R18}
uses exact congruence lattices and checks the finite
denominator expansion and changes of basis. Its test arrays are
finite examples. They give no density claim for the two
arithmetic sequences.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.


\begin{thebibliography}{99}\raggedright

\bibitem{P07} S.~Pineda Montoya, \emph{Lower densities for Bernoulli residues and Fermat quotients with moving targets}, companion manuscript (2026).

\bibitem{Matsdet} T.~Matsusaka,
\emph{One of the numbers $Z_{\mathcal A}(3)$ and $Z_{\mathcal A}(5)$
is non-zero}, arXiv:2611.36287 (2026),
\url{https://arxiv.org/abs/2611.36287}.

\bibitem{Bachdet} H.~Bachmann,
\emph{There are infinitely many non-Wolstenholme and non-Wieferich
primes}, arXiv:2612.09531 (2026),
\url{https://arxiv.org/abs/2612.09531}.

\bibitem{OgarkoW} V.~Ogarko, \emph{More than one quarter of primes are non-Wolstenholme}, preprint (2026), \href{https://arxiv.org/abs/2612.34727v1}{arXiv:2612.34727v1}. Data in \texttt{family.txt}.

\bibitem{OgW} V.~Ogarko, \emph{More than one third of primes are non-Wieferich}, preprint (2026), \href{https://arxiv.org/abs/2612.36233v2}{arXiv:2612.36233v2}.

\bibitem{GRSV17} O.~Goldreich, D.~Ron and M.~Sudan,
\emph{Chinese remaindering with errors}, ECCC Report TR98-062 (1998),
\url{https://eccc.weizmann.ac.il/eccc-reports/1998/TR98-062/index.html}.

\bibitem{BDFP18} J.~B\"ohm, W.~Decker, C.~Fieker and G.~Pfister,
\emph{The use of bad primes in rational reconstruction},
arXiv:1207.1651 (2012), \url{https://arxiv.org/abs/1207.1651}.

\bibitem{Luo18} J.~Luo,
\emph{Nonvanishing and linear independence of finite zeta values
at odd weights}, Hexagon preprint 2612.09039v1 (2026),
\url{https://hexagonmath.org/2612.09039v1}.

\end{thebibliography}
\end{document}